\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=27mm,headheight=14pt]{geometry}
\usepackage{microtype,booktabs,array,enumitem,fancyhdr,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,
  urlcolor=blue!45!black,breaklinks=true]{hyperref}
\hypersetup{pdftitle={An extremal vertex operator algebra of central charge c=64},
  pdfauthor={Gerald H\"ohn},
  pdfsubject={Construction of an extremal self-dual vertex operator algebra}}
\setlist{itemsep=3pt,topsep=5pt}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\newcommand{\F}{\mathbb F_2}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf1}
\newcommand{\Rep}{\operatorname{Rep}}
\newcommand{\Irr}{\operatorname{Irr}}
\newcommand{\Ind}{\operatorname{Ind}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Aut}{\operatorname{Aut}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\ch}{\operatorname{ch}}
\newcommand{\VecCat}{\operatorname{Vec}}
\newcommand{\BW}{\mathrm{BW}}
\newcommand{\bprod}{\boxtimes}
\newcommand{\pair}[2]{\langle #1,#2\rangle}

\title{An extremal vertex operator algebra\\
  of central charge \(c=64\)}
\author{Gerald H\"ohn\\[0.3em]
  \small Department of Mathematics, Kansas State University\\[0.3em]
  \small\href{mailto:gerald@monstrous-moonshine.de}
  {\texttt{gerald@monstrous-moonshine.de}}}
\date{20 November 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct an extremal self-dual vertex operator algebra of
central charge \(64\). It is a simple-current extension of a
strongly rational fixed-point algebra \(U\) in the tensor square
of the standard self-dual Barnes--Wall lattice orbifold of central
charge \(32\). The fusion group of \(U\) is a \(56\)-dimensional
hyperbolic quadratic space over \(\mathbb F_2\), which we identify
with the minuscule \(E_7(2)\)-module. Its weight-two labels are
the rational points of the Freudenthal variety. In the
exterior-power model, the map
\(\mu(u\wedge v)=uv(u+v)\) on \(\mathbb F_{256}\) defines a
maximal totally singular subspace avoiding that variety and hence
gives the extremal extension. We also prove
\(\Aut(U)\cong E_7(2)\) and determine the six distinct irreducible-module
characters, whose five nonvacuum lowest conformal weights are
\(2\), \(3\), \(4\), \(7/2\), \(9/2\).
\end{abstract}

\section{Introduction}

We construct an extremal self-dual vertex operator algebra (VOA)
of central charge \(64\).

\subsection{Definitions and main results}

All VOAs and their modules are over \(\C\). By a \emph{strongly rational}
VOA we mean a VOA \(V\) that is simple, rational,
\(C_2\)-cofinite, self-contragredient, and
graded as \(V=\bigoplus_{n\geq0}V_n\) with \(V_0=\C\one\).
For an ordinary or twisted module \(M\), write \(h(M)\) for
its lowest \(L_0\)-eigenvalue, without the shift by \(c/24\).
As in my thesis (\cite{Hoehn95}, Definition~2.1.1), a strongly
rational VOA \(V\) is called \emph{self-dual} (also called
\emph{holomorphic}) if, up to isomorphism,
its adjoint module \(V\) is its only irreducible ordinary module.

\emph{Extremality} is defined as in
\cite{Hoehn95}, Definition~5.2.1: the graded character agrees with
the vacuum Virasoro character through weight
\(\lfloor c/24\rfloor\) or, equivalently, there are no nonvacuum
Virasoro highest-weight vectors of positive weight at most
\(\lfloor c/24\rfloor\).
A self-dual VOA \(V\) of central charge \(64\) is extremal if and only if
\[
 V_1=0,\qquad V_2=\C\omega,
\]
where \(\omega\) is the Virasoro element of \(V\).

\begin{theorem}\label{thm:U-structure}
Let \(W=\widetilde V_{\BW_{32}}\) be the standard self-dual
\((-1)\)-orbifold, let \(A=O_2(\Aut(W))\cong2^{27}\), and let
\(\sigma\) exchange the factors of \(W\otimes W\). The fixed-point
algebra
\[
 U=(W\otimes W)^{\Delta A\times\langle\sigma\rangle}
\]
is strongly rational of central charge \(64\), with \(U_1=0\)
and \(U_2=\C\omega\). Its module category is pointed, with fusion
quadratic space
\[
 (D,\,q)\cong(\F^{56},\,q^+),\qquad q([M])=2h(M)\pmod2.
\]
Here \(q^+\) denotes a nondegenerate hyperbolic quadratic form.
The natural action on \(D\) identifies \(\Aut(U)\) with
\(E_7(2)\) in its \(56\)-dimensional minuscule representation.
Its five nonzero vector orbits have lowest conformal weights
\(2\), \(3\), \(4\), \(7/2\), \(9/2\). The modules of weight two
correspond exactly to the rational points of the Freudenthal
variety, and the six module characters are given in
Theorem~\ref{thm:six-characters}.
\end{theorem}

For \(d\in D\), write \(U_d\) for a representative of the
corresponding simple \(U\)-module, with \(U_0=U\).

\begin{theorem}\label{thm:main}
There is a maximal totally singular subspace \(H\subset D\)
containing no label of a weight-two module. The corresponding
simple-current extension
\[
 V_H=\bigoplus_{d\in H}U_d
\]
is strongly rational and self-dual, with
\[
 c(V_H)=64,\qquad (V_H)_1=0,\qquad (V_H)_2=\C\omega.
\]
In particular, \(V_H\) is extremal.
\end{theorem}

Since \(64\equiv16\pmod{24}\), every homogeneous component
\((V_H)_n\) is a conformal \(3\)-design
(\cite{HoehnCD}, Theorem~3.1).

The construction follows the extension principle developed in my
paper (\cite{HoehnGenera}, Section~4, Theorems~4.2 and~4.3):
a self-perpendicular isotropic subgroup of the fusion quadratic
space gives a self-dual simple-current extension. We use the
strongly rational formulation of \cite{EMS}, Theorem~4.2.

The fusion-space identification uses the lowest-weight
constituents of the permutation-twisted modules for \(W\otimes W\).
Their mutual fusion weights recover the cubic norm of the split
Albert algebra and hence the Freudenthal coordinates.

For the extension, write \(E=\mathbb F_{256}\) as an
eight-dimensional \(\F\)-space. In the exterior-power model
\(\Lambda^2E^*\oplus\Lambda^2E\), define
\[
 \mu:\Lambda^2E\longrightarrow E,\qquad
 \mu(u\wedge v)=uv(u+v).
\]
The subspace \(\im\mu^*\oplus\ker\mu\) is maximal totally
singular. A rank bound for its trace forms, together with the
quadratic equations of the Freudenthal variety, proves that it
avoids every rational rank-one vector.

The complete weight-two locus gives an upper bound
\(E_7(2)\) for \(\Aut(U)\). A permutation of four copies of
\(V_{\BW_{16}}^+\) supplies the additional automorphism needed
to attain that bound. The symmetry organizes the module characters
into six functions.

\paragraph{Conventions.}
For a strongly rational VOA \(V\), write \(\Rep(V)\) for its
modular tensor category of ordinary modules
(\cite{Hua}, Theorem~4.6), \(\Irr(V)\) for the set of isomorphism
classes of simple modules, and \(\bprod_V\) for the tensor product.
The notation \(M^*\) denotes the contragredient module.
Self-duality is equivalent to \(\Rep(V)\simeq\VecCat\) and is
stronger than self-contragredience \(V\cong V^*\), which is
already assumed in the definition of strong rationality.
For the grading specified above, rationality together with
\(C_2\)-cofiniteness is equivalent to regularity
(\cite{ABD}, Theorem~4.5).
We write \(Y(\omega,\,z)=\sum_{n\in\Z}L_nz^{-n-2}\).
A Virasoro highest-weight vector is a nonzero homogeneous vector
annihilated by every \(L_n\), \(n>0\).
For references with a preprint link, statement numbers follow that
version unless indicated otherwise.

\subsection{Extremal VOAs and related literature}
\label{sec:literature}

In my thesis (\cite{Hoehn95}, Section~5.2), I discussed extremal
self-dual VOAs of central charges \(8\), \(16\), \(24\), \(32\), \(40\); at that time
self-duality of the indicated rank-\(32\) and rank-\(40\) orbifolds
was still conjectural. I recorded that no extremal VOA of central
charge \(c\ge48\) was then known. These examples were subsequently
summarized in my conformal-design paper
(\cite{HoehnCD}, Example~3.2). To my knowledge,
Theorem~\ref{thm:main} gives the first new central-charge value
for an extremal self-dual VOA since those examples.

Following Witten \cite{Witten2007}, extremality was studied through
modular reconstruction
\cite{Manschot2007,ManschotMoore2010,MaloneyWitten2010,Ashrafi2020},
candidate characters for \(c=8m\) \cite{AvramisEtAl2007},
higher-genus identities
\cite{GaiottoYin2007,Yin2008,GaberdielKellerVolpato2010},
and modular differential equations
\cite{Gaberdiel2007,Gaiotto2008,GaberdielKeller2008}.
Keller, Mathys and Zadeh
(\cite{KellerMathysZadeh2018}, Section~5.6 and Appendix~B.2)
treated \(c=64\); their extremal specialization gives \(278511\)
weight-three Virasoro highest-weight vectors, in agreement with
\eqref{eq:character}.

In my preprint
(\cite{Hoehn2008Large}, Section~4, Corollary~9 and Theorem~11),
I ruled out the Monster-module structures suggested by Witten
at \(c=48\), under the hypotheses stated there; see also
\cite{Gaiotto2008}.
Restrictions from topological modular forms
\cite{LinPei2023} use additional hypotheses.
Superconformal variants
\cite{GaberdielEtAl2008,BenjaminEtAl2015,Harrison2016}
concern a different extremality condition.

Gem\"unden and Keller \cite{GemuendenKeller2019,GK} constructed
non-extremal self-dual lattice orbifolds at \(c=48\) and \(c=72\).
The proposed \(c=128\) construction in
\cite{KellerRobertsRoberts2026} assumes the vanishing of an anomaly
\(3\)-cocycle and has nonvacuum minimum \(4\); extremality would
require minimum \(6\). Ji and Tian \cite{JiTian2026} construct
full, nonchiral CFTs by asymmetric lattice orbifolds, with exact
Virasoro-primary gaps \(3\) and \(4\) in total dimension
\(h+\bar h\) and with unbounded central charge.

\subsection{Extremal even unimodular lattices}

Extremal VOAs were introduced as an analogue of extremal even
lattices and extremal doubly-even codes.

Known extremal even unimodular lattices include Nebe's rank-\(48\)
example \cite{Nebe2014}, rank-\(64\) examples of Quebbemann
\cite{Quebbemann1984} and Shimada \cite{Shimada2018,Shimada2022},
Nebe's rank-\(72\) example \cite{Nebe2012}, Bachoc and Nebe's two
rank-\(80\) examples \cite{BachocNebe1998}, and Sakamoto's two
rank-\(88\) examples
(\cite{Sakamoto2026}, Theorem~1.1). A computational construction in
rank \(112\) has been announced in \cite{Roiban2026}.
These results do not directly give extremal VOAs in these central
charges: a lattice VOA has a nonzero Heisenberg space in weight
one, and its standard \((-1)\)-orbifold contains the
\(n(n+1)/2\)-dimensional quadratic Heisenberg space in weight two.

\paragraph{Acknowledgements.}
I thank Christoph~A. Keller and Thomas Gem\"unden for discussions
concerning extremal VOAs. I also thank Sven M\"oller for drawing
my attention to \cite{JiTian2026} and Philipp H\"ohn for pointing
out the rank-\(112\) lattice construction announced in
\cite{Roiban2026}. These two works together motivated the approach
of the present paper.

\section{The fixed-point vertex operator algebra}
\label{sec:U}

Let \(W=\widetilde V_{\BW_{32}}\) be the standard self-dual
\((-1)\)-orbifold of the Barnes--Wall lattice VOA. Put
\[
 A=O_2(\Aut(W)),\qquad V=W\otimes W,\qquad
 G=\Delta A\times\langle\sigma\rangle,\qquad U=V^G,
\]
where \(\Delta A=\{(a,\,a):a\in A\}\) and \(\sigma\) exchanges
the two tensor factors. Thus \(G\cong(\Z/2)^{28}\).
We first record the properties of \(W\) needed to analyze \(U\).

I recorded the expected automorphism group of \(W\) in my
conformal-design paper (\cite{HoehnCD}, Example~3.2),
describing the group as likely to be
\(2^{27}{:}E_6(2)\). Shimakura
(\cite{Sh}, Theorem~2.30) subsequently proved the group shape
\(2^{27}.E_6(2)\).
For the detailed structural input used here we refer to Shimakura
(\cite{Sh}, Proposition~1.8, (2.1), Proposition~2.11,
Theorems~2.19 and~2.30):
\begin{equation}\label{eq:W-input}
 c(W)=32,\quad W_1=0,\quad \dim W_2=139504,\quad
 A=O_2(\Aut W)\cong 2^{27},\quad \Aut(W)/A\cong E_6(2).
\end{equation}
The VOA \(W\) is strongly rational and self-dual: the lattice
VOA is strongly rational, and its \((-1)\)-twisted minimum is
\(32/16=2\). The three nontrivial \(V_{\BW_{32}}^+\)-modules have
lowest weights \(1\), \(2\), \(5/2\), respectively. Thus the cyclic type is
\(4\cdot2\equiv0\pmod2\), all nontrivial minima are positive, and
the integral twisted summand is isotropic. The cyclic orbifold
theorem (\cite{EMS}, Theorem~5.16) therefore applies.
The quotient \(\Aut(W)/A\) acts irreducibly on \(A\)
(\cite{Sh}, Proposition~2.11) and is transitive on the \(139503\)
nonzero \(A\)-eigenspaces in the complement of \(\C\omega_W\),
one of which is one-dimensional with a nontrivial character
(\cite{Sh}, Section~2.4, Lemma~2.14 and Theorem~2.19).
Let \(S\subset A^*\) be the set of nontrivial \(A\)-characters
occurring in \(W_2\). Then
\begin{equation}\label{eq:W2}
 W_2=\C\omega_W\oplus\bigoplus_{\chi\in S}\C_\chi,
 \qquad |S|=139503,
\end{equation}
where \(\C_\chi\) is a one-dimensional \(A\)-module of character
\(\chi\), and \(S\) is a single \(\Aut(W)/A\)-orbit.
Here and below \(2^{27}.E_6(2)\) denotes group shape; no
splitting of this extension is assumed.

Since \(G\) is solvable, the fixed-point theorem
(\cite{CM}, Theorem~5.24 and Corollary~5.25), together with
Theorem~4.5 of \cite{ABD}, shows that \(U\) is strongly rational.
Its conformal vector is that of \(V\), so \(c(U)=64\), and
\begin{equation}\label{eq:U-low}
 U_1=0,\qquad
 U_2=\C(\omega_W\otimes\one+\one\otimes\omega_W).
\end{equation}
Indeed \(\Delta A\)-invariance leaves just the two conformal vectors
in \(V_2\), and \(\sigma\)-invariance leaves their sum.

\section{Twisted modules and the fusion quadratic space}
\label{sec:cohomology}
\label{sec:weights}

\subsection{The Albert module}

We use the split Albert module
\[
 J=M_3(\F)\oplus M_3(\F)\oplus M_3(\F)
\]
with invariant cubic
\begin{equation}\label{eq:norm}
 N(X,\,Y,\,Z)=\det X+\det Y+\det Z+\tr(XYZ).
\end{equation}
This is the three-matrix model in Cohen--Cooperstein \cite{CC};
their minus sign equals a plus sign in characteristic two.
The differential
\[
 a^\#=dN_a\in J^*
\]
is always regarded as a \emph{covector}. Pairings are the ordinary
coordinate pairing \(J^*\times J\to\F\). No identification of \(J\)
with \(J^*\), and no dual-adjoint convention, is needed.

In characteristic two the only nontrivial irreducible
\(E_6(2)\)-modules of degree at most \(27\) are the dual modules with
highest weights \(\lambda_1\) and \(\lambda_6\); see
\cite{Lu}, Theorems~2.3 and~4.4, Appendix~A.51.
The same degree bound shows that the irreducible \(27\)-dimensional
\(\F\)-module \(A\) is absolutely irreducible: a nontrivial
decomposition after extending scalars would have constituents of smaller
nontrivial degree. After possibly composing the chosen quotient
identification with the graph automorphism, we may therefore
identify \(A\) with \(J\) and \(A^*\) with \(J^*\).

There are three nonzero orbits, described by
\begin{equation}\label{eq:ranks}
 \begin{array}{c|c|r}
 \text{rank}&\text{condition}&\text{orbit size}\\ \hline
 1&a\ne0,\ a^\#=0&139503\\
 2&a^\#\ne0,\ N(a)=0&69193488\\
 3&N(a)=1&64884736
 \end{array}.
\end{equation}
The rank-one stabilizer has shape
\(2^{16}.\Omega_{10}^+(2)\), and the rank-three stabilizer is
\(F_4(2)\) \cite{CC}. The dual module has the same orbit sizes.
Consequently \(S\) in \eqref{eq:W2} is the dual rank-one orbit;
its stabilizer is also identified in \cite{Sh}, Corollary~2.24.

\subsection{Twisted conformal weights}

For the unique \(a\)-twisted \(W\)-module \(W(a)\), set
\(\rho_a=h(W(a))\), with \(\rho_0=0\).

Put \(R=V_{\BW_{16}}^+\). Its irreducible modules \(R_s\) form a
ten-dimensional plus-type quadratic fusion space \((S_{10},\,q_{10})\),
whose polar form is denoted by \(b_{10}\).
Their lowest weights are
\begin{equation}\label{eq:R-weights}
 h(R_s)=
 \begin{cases}
 0,&s=0,\\
 1,&s\ne0,\ q_{10}(s)=0,\\
 3/2,&q_{10}(s)=1.
 \end{cases}
\end{equation}
There are \(527\) nonzero singular labels and \(496\) nonsingular
labels; the singular nonvacuum modules have \(16\)-dimensional
weight-one spaces. The latter dimension also follows from
transitivity on nonzero singular labels and
\((V_{\BW_{16}}^-)_1\cong\C\otimes_{\Z}\BW_{16}\);
see \cite{Sh}, Proposition~1.8.
That proposition also gives rationality and \(C_2\)-cofiniteness of
\(R\). Its self-contragredience follows from the nondegenerate
invariant bilinear form on the lattice VOA: averaging over the
involution shows that the restriction to \(R\) is nondegenerate.
Thus \(R\) is strongly rational, and all its nontrivial irreducible
modules have positive lowest weight.
Shimakura's decomposition (\cite{Sh}, (2.1)) gives the full diagonal
extension
\begin{equation}\label{eq:diagonal-W}
 W=\bigoplus_{s\in S_{10}}R_s\otimes R_s.
\end{equation}

Permutation symmetries of simple-current extensions are treated
more generally in \cite{LamYu2026}, Section~5.
Let \(\iota\) be the literal flip on each summand in
\eqref{eq:diagonal-W}. It is a VOA automorphism.
Indeed, after choosing the same intertwining
operator in the two identical factors, every projected component
of the vertex operator is a scalar multiple of \(I_{s,t}\otimes
I_{s,t}\), by the tensor-product theorem for intertwining operators
(\cite{ADL}, Theorem~2.10) and fusion multiplicity one.
Swapping the two tensor positions commutes with this expression.
Shimakura's descriptions (2.2) and (2.4) place this flip in \(A\).

For \(t\in S_{10}\), let \(\gamma_t\in A\) act on the \(s\)-summand by
\((-1)^{b_{10}(s,\,t)}\). Write
\[
 \ch_s(z)=\tr_{R_s}\exp\bigl(2\pi i z(L_0-16/24)\bigr).
\]
For \(g\in\Aut(W)\), write
\(Z_W(g;\,z)=\tr_W\bigl(g\exp(2\pi iz(L_0-32/24))\bigr)\).
The trace function and its modular transform are
\begin{align}
 Z_W(\iota\gamma_t;\,z)
   &=\sum_s(-1)^{b_{10}(s,\,t)}\ch_s(2z),\,\label{eq:flip-trace}\\
 Z_W(\iota\gamma_t;\,-1/z)
   &=32\,\ch_t(z/2).\label{eq:flip-S}
\end{align}
For the second identity, use
\(S_{s,t}=2^{-5}(-1)^{b_{10}(s,\,t)}\)
(\cite{EMS}, Theorem~3.4) and Fourier orthogonality on the group
of order \(2^{10}\). Modular covariance and its normalization
(\cite{EMS}, Theorem~2.3 and Proposition~5.5) identify the
right-hand side of \eqref{eq:flip-S} with the character of the
unique \((\iota\gamma_t)\)-twisted \(W\)-module. Comparing
leading exponents gives
\[
 \rho_{\iota\gamma_t}-\frac{32}{24}
   =\frac12\left(h(R_t)-\frac{16}{24}\right),\qquad
 \rho_{\iota\gamma_t}=1+\frac{h(R_t)}2.
\]
Thus the three possible absolute weights are \(1\), \(3/2\), \(7/4\).

\begin{proposition}\label{prop:rho}
The twisted lowest weights are
\[
 \rho_a=
 \begin{cases}
 1,&\rank(a)=1,\\
 3/2,&\rank(a)=2,\\
 7/4,&\rank(a)=3.
 \end{cases}
 \qquad
 4\rho_a\equiv N(a)\pmod2.
\]
For rank-one \(a\), \(\dim W(a)_1=32\).
\end{proposition}

\begin{proof}
The traces of \(\iota\gamma_t\) on \(W_2\), for the three types of \(t\)
in \eqref{eq:R-weights}, are respectively
\[
 8432,\qquad 240,\qquad -272.
\]
The vacuum summand contributes zero flip trace in total weight two.
Each nonzero singular summand contributes \(16\) times its sign.
For \(t\ne0\), the singular Fourier sum is
\(16(-1)^{q_{10}(t)}-1\); for \(t=0\), it is \(527\).
The three distinct traces must represent the three nonzero
\(E_6(2)\)-orbits in \(A\).

Since \(\dim W_2^A=1\), character averaging gives
\begin{equation}\label{eq:trace-average}
 139504+139503\,t_1+69193488\,t_2+64884736\,t_3=2^{27},
\end{equation}
where \(t_i\) is the trace on the rank-\(i\) orbit. Among the six
permutations of \(8432\), \(240\), \(-272\), the unique solution is
\[
 (t_1,\,t_2,\,t_3)=(8432,\,240,\,-272).
\]
Together with \eqref{eq:flip-S}, this assigns twisted weights
\(1\), \(3/2\), \(7/4\) to ranks one, two, and three, respectively.

For \(t=0\), the leading coefficient of \(\ch_0\) is one,
so \eqref{eq:flip-S} gives \(\dim W(\iota)_1=32\).
Conjugacy gives the same dimension throughout the rank-one orbit.
\end{proof}

\subsection{An elementary abelian orbifold criterion}

Let a finite group \(B\) act faithfully on a strongly rational
self-dual VOA \(\mathcal V\), with \(\mathcal V^B\) strongly rational.
The \(B\)-graded category of twisted \(\mathcal V\)-modules has one
invertible simple object \(\mathcal V(b)\) in each homogeneous component
(\cite{McR}, Theorems~4.15 and~4.17). Its associator defines a class
\[
 \mathfrak a_B(\mathcal V)\in H^3(B,\,\C^\times),
\]
with trivial coefficient action. We call this the
\emph{orbifold \(3\)-cocycle class}; the group grading is part
of the definition. Restriction to the components indexed by a
subgroup gives the restriction of this class.

We use the following restriction calculation for elementary abelian
\(2\)-groups.

\begin{lemma}\label{lem:cyclic-detection}
Let \(\Gamma=(\Z/2)^r\). Restriction to all subgroups of order two gives an
injective map
\[
 H^3(\Gamma,\,\C^\times)\longrightarrow
 \prod_{0\ne v\in \Gamma}H^3(\langle v\rangle,\,\C^\times).
\]
With the latter factors identified with \(\F\), its image consists
of the functions
\begin{equation}\label{eq:boolean-type}
 f(v)=\sum_i c_i v_i+\sum_{i<j}c_{ij}v_iv_j
                 +\sum_{i<j<k}c_{ijk}v_iv_jv_k .
\end{equation}
\end{lemma}

\begin{proof}
The split integral homology K\"unneth theorem gives
\[
 H_1(\Gamma,\,\Z)\cong(\Z/2)^r,\qquad
 H_2(\Gamma,\,\Z)\cong(\Z/2)^{\binom r2},
 \qquad
 H_3(\Gamma,\,\Z)\cong(\Z/2)^{\,r+\binom r2+\binom r3}.
\]
The splitting excludes \(\Z/4\)-extensions.

Since \(\C^\times\) is divisible, the universal coefficient theorem identifies
\(H^3(\Gamma,\,\C^\times)\) with
\(\operatorname{Hom}(H_3(\Gamma,\,\Z),\,\C^\times)\). It is therefore
elementary abelian of the displayed rank.

For \(x\), \(y\), \(z\) in \(\Gamma\), consider the normalized multiplicative cocycles
\[
 (-1)^{x_i y_i z_i},\qquad
 (-1)^{x_i y_j z_j}\quad(i<j),\qquad
 (-1)^{x_i y_j z_k}\quad(i<j<k).
\]
Their exponents are trilinear over \(\F\), so the cocycle equation
holds directly. On the cyclic subgroup generated by \(v\), they
restrict to the standard nontrivial \(C_2\)-cocycle to the powers
\(v_i\), \(v_iv_j\), \(v_iv_jv_k\), respectively. In particular a normalized
coboundary evaluates to \(1\) on \((v,\,v,\,v)\), whereas the
nontrivial normalized \(C_2\)-cocycle evaluates to \(-1\).

The squarefree Boolean monomials of degrees one, two, and three are
linearly independent as functions on \(\F^r\). Thus these cocycle
classes are independent; their number equals the computed dimension
of \(H^3\), so they form a basis. Both claims follow.
\end{proof}

For an involution \(g\) of a strongly rational self-dual VOA \(\mathcal V\),
cyclic orbifold theory gives \(4h(\mathcal V(g))\in\Z\) and assigns the type
\begin{equation}\label{eq:type-convention}
 t_g=4h(\mathcal V(g))\pmod{2};
\end{equation}
see \cite{EMS}, Theorem~5.11, definition of type, and Theorem~5.13.
Its identification with \(\mathfrak a_{\langle g\rangle}(\mathcal V)\)
can be checked directly in the order-two case. Write that
restriction as \(s[\epsilon]\), where
\(\epsilon(i,\,j,\,k)=(-1)^{ijk}\). A simple object of nontrivial
\(C_2\)-degree in
\(Z(\VecCat_{C_2}^{\epsilon^s})\) has a projective centralizer scalar
\(u\) satisfying \(u^2=(-1)^s\), by the half-braiding hexagon.
Its twist square is therefore \((-1)^s\).
The VOA twist square, for a constituent of \(\mathcal V(g)\), is
\[
 \exp(4\pi i h)=\exp(4\pi i h(\mathcal V(g)))
                =(-1)^{4h(\mathcal V(g))},
\]
since constituent weights differ by half-integers and
\(4h(\mathcal V(g))\in\Z\) (\cite{EMS}, Theorem~5.11).
This proves \(s=t_g\). A possible inverse-cocycle convention has
no effect on a class of order two.
The ribbon twist here is \(\exp(2\pi i h)\),
not the character \(T\)-eigenvalue \(\exp(2\pi i(h-c/24))\).

\begin{proposition}[An elementary abelian orbifold criterion]
\label{prop:pointed}
Let \(\mathcal V\) be a strongly rational self-dual VOA and let
\(\Gamma\subset\Aut(\mathcal V)\) be a finite elementary abelian \(2\)-group.
Suppose that
\[
 h(\mathcal V(g))\in\tfrac12\Z_{>0}\qquad(1\ne g\in\Gamma).
\]
Then \(\mathcal V^\Gamma\) is strongly rational, every nonvacuum irreducible
\(\mathcal V^\Gamma\)-module has positive lowest weight, and
\[
 \mathfrak a_\Gamma(\mathcal V)=0,\qquad
 \Rep(\mathcal V^\Gamma)\simeq Z(\VecCat_\Gamma)
\]
as ribbon categories. In particular, its fusion group is
elementary abelian of order \(|\Gamma|^2\), with hyperbolic
quadratic form \([M]\mapsto2h(M)\pmod2\).
\end{proposition}
\begin{proof}
Since \(\Gamma\) is solvable, fixed-point regularity
(\cite{CM}, Theorem~5.24 and Corollary~5.25), together with
Theorem~4.5 of \cite{ABD}, gives strong rationality of \(\mathcal V^\Gamma\).
Every simple \(\mathcal V^\Gamma\)-module is a constituent of some
\(\mathcal V(g)\), by \cite{McR}, Theorems~4.15 and~4.17.
The nontrivial twisted modules have positive minima by hypothesis,
and only the vacuum constituent of \(\mathcal V|_{\mathcal V^\Gamma}\) contains
weight zero. This proves positivity.

For every nonidentity \(g\), the cyclic type
\(4h(\mathcal V(g))\pmod2\) is zero. Thus
Lemma~\ref{lem:cyclic-detection} gives
\(\mathfrak a_\Gamma(\mathcal V)=0\).
The center-description theorem
(\cite{DNR}, Theorem~6.2(4) and Remark~7.2) now applies.
Positivity identifies categorical dimensions with positive
Frobenius--Perron dimensions and hence identifies the spherical
structure and conformal-weight ribbon twist.
The simple objects of \(Z(\VecCat_\Gamma)\) are the pairs
\((g,\,\chi)\), with componentwise product and twist \(\chi(g)\).
This proves the assertions about the fusion group and quadratic
form.
\end{proof}

\subsection{Application to the doubled action}

Write \(d_a=(a,\,a)\) and \(p_a=(a,\,a)\sigma\). The nonidentity
elements of \(G\) are \(d_a\) for \(a\ne0\) and \(p_a\) for all \(a\).
Their twisted lowest weights are
\begin{equation}\label{eq:V-weights}
 h(V(d_a))=2\rho_a,\qquad h(V(p_a))=\frac{c(W)}{16}=2.
\end{equation}
Indeed, \(V(d_a)=W(a)\otimes W(a)\). Also \(p_a\) is conjugate to
\(\sigma\) by \((a,\,1)\), and a transposition twist satisfies
\(L_0^{\mathrm{tw}}=\tfrac12L_0+c(W)/16\), where
the central charge is that of one tensor factor
(\cite{BDM}, proof of Theorem~3.9(3), Theorem~4.4).
The lowest-weight space of each \(V(p_a)\) is one-dimensional.

\begin{proposition}\label{prop:associator-zero}
The orbifold \(3\)-cocycle class \(\mathfrak a_G(V)\) is zero,
and
\begin{equation}\label{eq:actual-category}
 \Rep(U)\simeq Z(\VecCat_G),\qquad
 D=\Irr(U)\cong\F^{56}.
\end{equation}
This is a ribbon equivalence. Every simple object is invertible,
and every nonvacuum irreducible module has positive lowest weight.
The binary conformal-weight form
\begin{equation}\label{eq:q-convention}
 q([M])=2h(M)\pmod2,\qquad
 b(d,\,e)=q(d+e)+q(d)+q(e)
\end{equation}
is nondegenerate and hyperbolic. In particular, \(q(d)=0\)
means integral conformal weight.
\end{proposition}
\begin{proof}
Every nonidentity element of \(G\) is either \(d_a\), \(a\ne0\),
or \(p_a\). Proposition~\ref{prop:rho} and
\eqref{eq:V-weights} show that their twisted modules have
positive half-integral minima. Proposition~\ref{prop:pointed}
therefore applies to the full group \(G\).
\end{proof}

The \emph{twisting-label homomorphism} \(\nu\) gives the canonical
exact sequence
\[
 0\longrightarrow G^*\longrightarrow D
   \xrightarrow{\nu}G\longrightarrow0,
 \qquad (-1)^{b(\chi,\,d)}=\chi(\nu(d)).
\]
Here \(\chi\in G^*\), \(d\in D\), and \(\nu([M])=g\) when
\(M\) is a constituent of \(V(g)|_U\).
The kernel \(G^*\) labels the eigenspaces in \(V|_U\).
A compatible identification \(D\cong G\oplus G^*\) is
noncanonical; in such coordinates the twist of \((g,\,\chi)\)
is \(\chi(g)\).

\section{The Freudenthal module and the weight-two locus}
\label{sec:geometry}
\label{sec:freudenthal}

The fusion category determines conformal weights modulo \(\Z\).
To identify the weight-two locus, we first determine certain
absolute fusion weights.

\subsection{Permutation-twisted modules and absolute fusion weights}
\label{sec:fusion}

For \(a\in A\), let \(F_a\) be the unique
simple \(U\)-module containing the one-dimensional subspace
\(V(p_a)_2\) of
\(V(p_a)\). Then
\[
 h(F_a)=2,\quad q(F_a)=0,\quad \nu(F_a)=p_a.
\]
The automorphism \(r_c=(c,\,1)\) normalizes \(G\) and sends
\(F_a\) to \(F_{a+c}\).

\begin{proposition}\label{prop:fusion-weight}
For all \(a\) and \(b\) in \(A\),
\begin{equation}\label{eq:exact-fusion-weight}
 h(F_a\bprod_U F_b)=2\rho_{a+b}.
\end{equation}
\end{proposition}

To prove the proposition, put
\[
 X=W^A,\qquad Y=(X\otimes X)^\sigma=V^{\mathcal K},\qquad
 \mathcal K=(A\times A)\rtimes\langle\sigma\rangle .
\]
Then \(G\trianglelefteq\mathcal K\), \(\mathcal K/G\cong A\),
and each \(r_c\) fixes \(Y\) pointwise.
As in Section~\ref{sec:U}, the finite \(2\)-group orbifold theorems
(\cite{CM}, Theorem~5.24 and Corollary~5.25;
\cite{ABD}, Theorem~4.5) show that \(X\) and \(Y\) are strongly rational.
Completeness of twisted-module constituents and the corresponding
equivariantization equivalence follow from
\cite{McR}, Theorems~4.15 and~4.17.

Every nonvacuum \(X\)-module has positive weight: this follows
from Proposition~\ref{prop:rho} for twisted constituents, and
from \(W_0=\C\one\) for untwisted ones. The untwisted \(Y\)-modules
arise from \(P\otimes Q\), with \(P\) and \(Q\) in \(\Irr(X)\); only the
symmetric vacuum constituent contains weight zero.
Permutation-twisted constituents have weights at least
\(2+h(P)/2>0\). Thus every nonvacuum \(Y\)-module also has
positive weight.

For the full twisted module \(T_\sigma(X)\), the fusion tensor
square over \(X\otimes X\) is determined by
\cite{DongXuYu2025}, Theorem~4.6.
We need the following statement for its lowest-weight
\(Y\)-constituent.

\begin{lemma}[Lowest-weight summands of a tensor square]\label{lem:lowest-weight}
Let \(T\) be the simple \(Y\)-constituent
of \(T_\sigma(X)\) containing its one-dimensional homogeneous
subspace of weight \(c(X)/16\). Then \(T\cong T^*\), and
for every \(P\in\Irr(X)\) the
fusion product \(T\bprod_YT\) contains a simple summand of lowest
weight \(2h(P)\), arising from
\((P\otimes P^*)|_Y\).
\end{lemma}

\begin{proof}
The category \(\Rep(Y)\) is rigid and semisimple.
All modules used below restrict to finite-length ordinary
\(Y\)-modules.

Assign the modules \(T_\sigma(X)\), \(P\otimes P^*\), \(T_\sigma(X)\) to
the marked points \(0\), \(1\), \(\infty\) of the base sphere, with
monodromies \(\sigma\), \(1\), \(\sigma\). The connected covering is
\(z=w^2\); the modules at the marked points \(0\), \(1\), \(-1\), \(\infty\)
of the covering sphere are \(X\), \(P\), \(P^*\), \(X\). Propagation of the
vacuum modules reduces the conformal block to the contragredient
pairing between \(P\) and \(P^*\). Here conformal blocks and
propagation are used in the algebraic-analytic definitions of
\cite{Gui}, Sections~1.2 and~1.3.

Choose lowest-weight vectors \(p\), \(p^*\) with
\(\pair{p^*}{p}\ne0\). The cover block is nonzero on
\((\one,\,p,\,p^*,\,\one)\). At the two unramified marked points the
changes to lifted coordinates have nonzero derivatives; positive
Virasoro modes annihilate lowest-weight vectors, so these changes
only multiply the value by nonzero scalars. Propagation of the
vacuum vectors also preserves its nonzero value.

Gui's cover theorem (\cite{Gui}, Theorem~2.25) identifies the base and
cover blocks as the \emph{same underlying linear functional},
not merely as abstract vector spaces. Therefore the base block
is nonzero on \((t,\,p\otimes p^*,\,t)\), where \(t\) spans the
lowest-weight space of \(T_\sigma(X)\).

By \cite{Gui}, Theorem~4.10, this block determines a twisted
intertwining operator. Restricting the vertex operators to \(Y\)
gives an ordinary \(Y\)-intertwining operator by
\cite{Gui}, Remark~4.6: the relevant \(L_0\)-eigenspaces are
finite-dimensional and the spectrum is bounded below.
The conformal vector is unchanged. Restrict the first and third
entries to \(T\). This lowest-weight coefficient remains
nonzero. Decomposing \(p\otimes p^*\) among simple
\(Y\)-constituents gives a constituent \(M\) for which the
three-point block with \(T\), \(T\) is nonzero. Its lowest weight is
exactly \(2h(P)\): this weight occurs in \(M\), whereas the entire
ambient module \(P\otimes P^*\) has no smaller weight.

Contragredient compatibility
(\cite{Gui}, Theorem~2.23) makes \(T_\sigma(X)\) self-contragredient.
Its nondegenerate graded pairing pairs its unique lowest-weight line
with itself; hence \(T^*\cong T\).
The restricted three-point block therefore gives a nonzero
intertwining operator of type \(\binom{T}{M\ T}\). Rigidity gives
\[
 0\ne\operatorname{Hom}_Y(M\bprod_YT,\,T)
   \cong\operatorname{Hom}_Y(M,\,T\bprod_YT^*).
\]
By semisimplicity, \(M\) is a simple summand of \(T\bprod_YT\),
as required.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fusion-weight}]
\emph{Step 1: the simple-current extension \(Y\subset U\).}
Write \(W=\bigoplus_{\chi\in A^*}W_\chi\) as an \(X\)-module.
Its summands are simple currents indexed by \(A^*\), and
\begin{equation}\label{eq:U-over-Y}
 U=\bigoplus_{\chi\in A^*}(W_\chi\otimes W_\chi)^+
\end{equation}
is a simple-current extension of \(Y\) with \(|A|\) summands.
Indeed, \(\mathcal K/G\cong A\)
acts on \(U\), its fixed algebra is \(Y\), and \((c,\,1)\) acts on
the \(\chi\)-summand by \(\chi(c)\). The tensor subcategory
generated by these summands is \(\Rep(A)\)
(\cite{DNR}, Theorem~6.1). Consequently each summand
in \eqref{eq:U-over-Y} is invertible in \(\Rep(Y)\). Moreover \(U\), as an algebra
object in this subcategory, corresponds to \(\operatorname{Fun}(A)\)
(\cite{DNR}, Theorem~6.3). In particular the multiplication of any
two character summands is nonzero.

\emph{Step 2: the restriction of \(F_a\).}
In the permutation-twisted module \(V(\sigma)=T_\sigma(W)\),
the underlying space is \(W\), with grading \(L_0^W/2+2\).
The construction (\cite{BDM}, (2.7), (3.13) and Theorem~3.9)
lifts \(d_a\) to \(a\) and \(\sigma\) to \((-1)^{L_0^W}\);
these commuting operators fix the lowest-weight line.
By the equivariantization above, their common fixed space is
\(F_0=\bigoplus_{m\ge0}X_{2m}\).
Restriction of the same construction to \(X\otimes X\)
identifies this space, as a \(Y\)-module, with the constituent
\(T\) of \(T_\sigma(X)\) containing its lowest-weight line.
Since \(r_a\) fixes \(Y\) pointwise and sends \(F_0\) to \(F_a\),
\begin{equation}\label{eq:restriction}
 \Res_Y^U F_a\cong T\qquad(a\in A).
\end{equation}

\emph{Step 3: local induction.}
Every simple-current summand \(K\) of \(U\) acts nontrivially
on the simple underlying object \(T=\Res F_0\): otherwise
the module axiom and the nonzero product
\(K^{-1}\bprod K\to\one\) would contradict the unit action.
Thus \(K\bprod T\cong T\). Since \(\theta_K=1\), balancing
shows that \(T\) centralizes \(U\), as do \(T\bprod_YT\)
and all its simple summands. Free induction is consequently
local and braided monoidal
(\cite{CKM}, Proposition~2.65 and Theorem~2.67).
The local-module tensor product agrees with VOA fusion by
\cite{CKM}, Theorem~3.65, since \(Y\) and \(U\) are strongly rational
and \(U\) is a finite object of \(\Rep(Y)\).

By induction--restriction adjunction
(\cite{CKM}, Lemma~2.61) and \eqref{eq:restriction}, each of the
\(|A|\) distinct modules \(F_a\) occurs once in \(\Ind_Y^U T\).
They exhaust it because
\(\Res\Ind T=U\bprod_YT\cong T^{\oplus|A|}\).
Monoidality now gives
\[
 \Ind_Y^U T\cong\bigoplus_{a\in A}F_a,\qquad
 \Ind(T\bprod_YT)\cong
 \left(\bigoplus_aF_a\right)\bprod_U
 \left(\bigoplus_bF_b\right).
\]

\emph{Step 4: the absolute conformal weight.}
Fix \(u\ne0\), and choose an \(X\)-constituent \(P\) of \(W(u)\)
containing a lowest-weight vector. Then \(h(P)=\rho_u\), and
\(P^*\) also occurs in \(W(u)|_X\), since \(u^{-1}=u\).
Lemma~\ref{lem:lowest-weight} gives a constituent \(M\) of
\(T\bprod_YT\), also arising in \(W(u)\otimes W(u)\), with
\(h(M)=2\rho_u\). The unit summand of \(U\) gives an injective
\(Y\)-map \(M\to\Res\Ind M\); thus some simple \(U\)-summand
\(N\) of \(\Ind M\) contains a vector of weight \(2\rho_u\).

We claim that \(\nu(N)=d_u\). Using \(Y=V^{\mathcal K}\), put
\(g=\nu(N)\). Then
\[
 \operatorname{Hom}_U(\Ind M,\,N)
 \cong\operatorname{Hom}_Y(M,\,\Res N)\ne0.
\]
Thus \(M\) occurs in both \(V(g)|_Y\) and \(V(d_u)|_Y\).
Twisted modules labeled by different \(\mathcal K\)-conjugacy
classes have disjoint simple \(Y\)-constituents
(\cite{DNR}, Theorem~5.1(1)). Since \(d_u\) is central in
\(\mathcal K\), its conjugacy class is a singleton, so \(g=d_u\).
The displayed induced product decomposition consequently makes
\(N\) one of \(F_a\bprod F_{a+u}\).

Every module with twisting label \(d_u\) occurs in
\(W(u)\otimes W(u)\), whose
minimum is \(2\rho_u\). Hence \(h(N)=2\rho_u\).
The normalizer translations act transitively on the pairs
\((a,\,a+u)\) and preserve conformal weight, proving the equality
for every pair. For \(u=0\), the equality follows from \(F_a^2=U\),
since \(D\) has exponent two.
\end{proof}

\subsection{The Freudenthal coordinates}

Define
\[
 \mathcal E=\F\oplus J\oplus\F\oplus J^*,\qquad
 Q(\alpha,\,a;\,\beta,\,B)=\alpha\beta+\pair{B}{a}.
\]
Its polar form is denoted by \(B_{\mathcal E}\). For \(a\in J\), put
\begin{equation}\label{eq:f-vector}
 f_a=(1,\,a;\,N(a),\,a^\#).
\end{equation}
Euler's identity for a cubic in characteristic two gives
\(\pair{a^\#}{a}=N(a)\). Cubic expansion then gives
\begin{equation}\label{eq:gram}
 Q(f_a)=0,\qquad B_{\mathcal E}(f_a,\,f_b)=N(a+b).
\end{equation}
On the fusion group, Propositions~\ref{prop:rho} and
\ref{prop:fusion-weight} give
\[
 b(F_a,\,F_b)=4\rho_{a+b}\pmod2=N(a+b).
\]

\begin{proposition}\label{prop:coordinates}
There is a unique linear isometry
\(\Phi:(D,\,q)\to(\mathcal E,\,Q)\) sending \(F_a\) to \(f_a\).
For the character
\begin{equation}\label{eq:character-module}
 E_{\beta,B}:\quad d_a\sigma^s\longmapsto
                    (-1)^{\beta s+\pair{B}{a}},
\end{equation}
its corresponding simple module has image \((0,\,0;\,\beta,\,B)\).
\end{proposition}

\begin{proof}
The vectors \(f_a\) span \(\mathcal E\). Indeed, a linear functional
vanishing on all of them would give an identically zero Boolean
polynomial
\[
 c+\ell(a)+\pair{a^\#}{v}+dN(a).
\]
In the coordinates \eqref{eq:norm}, \(N\) is a sum of \(45\)
distinct squarefree cubic monomials. Each of its \(27\) derivatives
has five quadratic monomials, and these \(135\) monomials are
mutually distinct. The derivative polynomials are therefore
independent. Constant, linear, quadratic, and cubic squarefree
monomials are independent as functions on \(\F^{27}\), so all
coefficients vanish.

Because the form on \(\mathcal E\) is nondegenerate, the Gram
matrix of the \(f_a\) has rank \(56\). The equal Gram matrix of
the \(F_a\) forces them to span the \(56\)-dimensional
space \(D\). By equality of the Gram matrices, a relation among
one family gives a linear combination of the other that is
orthogonal to every member of that family. Nondegeneracy forces
this combination to vanish. Thus the assignment extends to an
isometry of polar forms.
Both quadratic forms vanish on the spanning family; their
difference is linear and hence zero. This proves existence and
uniqueness.

The module indexed by \eqref{eq:character-module} pairs with
\(F_a\) as \(\beta+\pair{B}{a}\). The vector
\((0,\,0;\,\beta,\,B)\) has exactly these pairings with every \(f_a\).
Nondegeneracy proves the final assertion.
\end{proof}

\subsection{The weight-two locus}

For rank-one \(u\), put
\[
 \beta_u(a)=\pair{a^\#}{u},\qquad
 H_u(a)=(a+u)^\#+a^\#+u^\#.
\]
Since \(u^\#=0\), cubic expansion yields
\begin{equation}\label{eq:boundary-points}
 f_a+f_{a+u}=(0,\,u;\,\beta_u(a),\,H_u a).
\end{equation}

\begin{lemma}\label{lem:rank10}
For every nonzero rank-one \(u\), the linear map \(H_u\) has
rank \(10\), and \(\beta_u\) is constant on its fibers.
Consequently \eqref{eq:boundary-points} gives exactly \(2^{10}\)
distinct vectors as \(a\) varies.
\end{lemma}
\begin{proof}
The \(E_6(2)\)-action preserves \(N\) and is transitive on rank-one
vectors. It suffices to take \(u=(E_{11},\,0,\,0)\) in
\eqref{eq:norm}. Direct differentiation gives
\begin{equation}\label{eq:beta-normal}
 \beta_u(X,\,Y,\,Z)
 =x_{22}x_{33}+x_{23}x_{32}
     +y_{11}z_{11}+y_{12}z_{21}+y_{13}z_{31}.
\end{equation}
This consists of five disjoint hyperbolic pairs; its remaining
seventeen coordinates form a radical on which it is identically
zero. Its polar map is \(H_u\), proving the claims for this \(u\).
Norm invariance gives
\[
 \beta_{gu}(ga)=\beta_u(a),\qquad
 H_{gu}(ga)=(g^{-1})^*H_u(a),
\]
which transports the assertions to every rank-one vector.
\end{proof}

By Proposition~\ref{prop:fusion-weight}, all \(1024\) corresponding
distinct \(U\)-modules have weight two. The full \(d_u\)-twisted
module has a lowest-weight space of dimension
\[
 \dim\bigl(W(u)_1\otimes W(u)_1\bigr)=32^2=1024.
\]
Each of these distinct modules contributes at least one line to
this space. Equality proves that they exhaust it and that each
has a one-dimensional lowest-weight space.

\begin{proposition}\label{prop:bad-set}
Every nonvacuum simple \(U\)-module has lowest weight at least two.
The images under \(\Phi\) of the labels of weight-two modules
form the disjoint union
\begin{align}
 \mathcal B_{\mathrm{unt}}
   &=\{(0,\,0;\,1,\,0)\}\cup
     \{(0,\,0;\,\beta,\,B):B\in S,\ \beta\in\F\},\,\label{eq:bad-unt}\\
 \mathcal B_{\mathrm{diag}}
   &=\{(0,\,u;\,\beta_u(a),\,H_u a):
           u\ne0,\ u^\#=0,\ a\in J\},\,\label{eq:bad-diag}\\
 \mathcal B_{\mathrm{perm}}
   &=\{f_a:a\in J\}.\label{eq:bad-perm}
\end{align}
Put \(\mathcal B=\mathcal B_{\mathrm{unt}}\sqcup
\mathcal B_{\mathrm{diag}}\sqcup\mathcal B_{\mathrm{perm}}\).
The three sets have respective sizes
\[
 279007,\qquad 142851072,\qquad 134217728,
\]
and their total size is \(277347807\).
\end{proposition}
\begin{proof}
The ordinary module \(V\) has
\(V_2=W_2\otimes\one+\one\otimes W_2\).
Its \(\sigma\)-eigenspaces and \eqref{eq:W2} give
\eqref{eq:bad-unt}, with the vacuum constituent omitted.
The preceding dimension argument gives exactly
\eqref{eq:bad-diag} for rank-one diagonal twisting labels.
The other diagonal minima are \(3\) and \(7/2\).
Every \(V(p_a)\) has a one-dimensional weight-two subspace,
giving \eqref{eq:bad-perm}. The ordinary module \(V\) has no
weight-one vectors, and every nontrivially twisted module has
minimum at least two. Completeness of their irreducible
\(U\)-constituents excludes additional cases.
\end{proof}

We call \(\mathcal B\) the \emph{obstruction set} and also view
it as a subset of \(D\) via \(\Phi^{-1}\).

\subsection{The Freudenthal variety}

Put \(k=\overline{\F}\). Let
\begin{equation}\label{eq:freudenthal-chart}
 \Omega=\overline{\{[1,\,a;\,N(a),\,a^\#]:a\in J\otimes_{\F} k\}}
       \ \subset\ \mathbb P(\mathcal E\otimes_{\F} k),
\end{equation}
where the bar denotes Zariski closure over \(k\).
The cubic \eqref{eq:norm} is the norm of the split Albert algebra:
it is the first Tits construction for \(M_3(\F)\) with parameter
\(1\); see \cite{GPR}, (12.3) and Example~12.2(b).
The associated cubic embedding \eqref{eq:freudenthal-chart}
is the standard open chart of the Freudenthal variety
\(E_7/P_7\) in the minuscule \(56\)-dimensional representation.
For the cubic construction, its equivalence with the weight-coordinate
model, and the small-field convention, see
\cite{DSSV}, Definition~10.1, Theorem~10.4, Remark~10.5 and
Section~10.4. The associated split group of type \(E_7\)
over arbitrary base rings is described in
\cite{GPR}, Sections~16--17, especially Theorem~17.4.
To compare with the vector-valued Jordan adjoint, write
\(a^{\#_J}\in J\) for that adjoint and \(T_J\) for the
nondegenerate trace pairing of the Albert algebra. The identity
\[
 T_J(a^{\#_J},\,-)=dN_a
\]
is \cite{GPR}, (6.4), valid in all scalar extensions.
Transporting the cited construction through this trace pairing
therefore gives exactly our covector convention \(a^\#=dN_a\).

In particular, \(\Omega\) is defined over \(\F\).
A nonzero vector whose projective class belongs to \(\Omega\)
will be called a \emph{Freudenthal rank-one vector}.

\begin{proposition}\label{prop:bad-in-freudenthal}
The obstruction set \(\mathcal B\) of
Proposition~\ref{prop:bad-set} is exactly the set of rational
Freudenthal rank-one vectors. Equivalently, identifying a rational
projective point with its unique nonzero \(\F\)-representative,
\(\mathcal B=\Omega(\F)\).
\end{proposition}
\begin{proof}
The vectors in \(\mathcal B_{\mathrm{perm}}\) belong to the chart
by definition.

Let \(0\ne u\in J\) have Albert rank one. Then \(u^\#=0\), and
Euler's identity gives \(N(u)=0\). For an indeterminate \(t\),
cubic expansion gives the polynomial identities
\[
 \begin{aligned}
 N(a+tu)&=N(a)+t\,\pair{a^\#}{u},\\
 (a+tu)^\#&=a^\#+tH_u a.
 \end{aligned}
\]
Consequently
\[
 f_{a+tu}=f_a+t(0,\,u;\,\beta_u(a),\,H_u a).
\]
The point at infinity of this projective line is
\([0,\,u;\,\beta_u(a),\,H_u a]\). It belongs to \(\Omega\), proving
the assertion for \(\mathcal B_{\mathrm{diag}}\).

Let \(B_0\in J^*\) be the coordinate covector extracting \(x_{33}\).
It is a weight vector of the dual minuscule \(E_6\)-module and
belongs to its rank-one orbit \(S\); compare the three-matrix
model and the duality in \cite{CC}.
For \(\varepsilon\in\F\), take
\[
 a(t)=(\operatorname{diag}(t,\,t,\,\varepsilon),\,0,\,0).
\]
Then
\[
 N(a(t))=\varepsilon t^2,\qquad
 a(t)^\#=(\operatorname{diag}(\varepsilon t,\,\varepsilon t,\,t^2),\,0,\,0),
\]
where the second expression lists covector coordinates in the
dual coordinate basis. The leading term of \(f_{a(t)}\), after
multiplication by \(t^{-2}\), gives the point
\([0,\,0;\,\varepsilon,\,B_0]\) at infinity. The \(E_6(2)\)-action
\[
 (\alpha,\,a;\,\beta,\,B)\longmapsto
       (\alpha,\,ga;\,\beta,\,(g^{-1})^*B)
\]
preserves the chart and is transitive on \(S\). Hence all the
points \([0,\,0;\,\varepsilon,\,B]\), \(B\in S\), lie in \(\Omega\).
Finally, the curve \(a(t)=(tI_3,\,0,\,0)\), scaled by \(t^{-3}\),
gives \([0,\,0;\,1,\,0]\). Thus \(\mathcal B\subset\Omega(\F)\).

The transitive \(E_7(2)\)-action has point stabilizer \(P_7(2)\),
of order \(2^{27}|E_6(2)|\). The split-group order formulas give
\[
 |\Omega(\F)|
 =\frac{|E_7(2)|}{2^{27}|E_6(2)|}
 =(2^5+1)(2^9+1)(2^{14}-1)
 =277347807.
\]
This equals \(|\mathcal B|\) by Proposition~\ref{prop:bad-set},
so the containment is an equality.
\end{proof}

\section{An extremal self-dual extension}
\label{sec:extension}
\label{sec:theoretical}

We now construct one maximal totally singular subspace avoiding
\(\mathcal B\). All varieties and subspaces in
this section are defined over \(\F\), unless otherwise stated.

\subsection{The extension criterion}

\begin{corollary}[Extremality criterion]\label{cor:extremality}
For any maximal totally singular subspace \(H\subset D\),
the simple-current extension
\[
 V_H=\bigoplus_{d\in H}U_d
\]
is strongly rational and self-dual. It is extremal if and only if
\(H\cap\mathcal B=\varnothing\).
\end{corollary}
\begin{proof}
Following \cite{HoehnGenera}, Section~4, we use the self-dual
extension associated with \(H\). The strongly rational existence
theorem (\cite{EMS}, Theorem~4.2), the VOA form of the
Lagrangian-subgroup construction (\cite{DMNO}, Section~5.3),
applies: \(U\) is strongly rational, its nonvacuum irreducible modules have positive lowest
weight, and \(H\) is isotropic and self-perpendicular.
Every included module has integral lowest weight.
By \eqref{eq:U-low}, the vacuum summand contributes no weight one
and only the conformal vector in weight two.
Proposition~\ref{prop:bad-set} lists exactly the nonvacuum
integral-weight summands which contribute in these degrees.
Thus \(V_H\) is extremal exactly when none is included.
\end{proof}

\subsection{The exterior-power model}

Let \(E=\mathbb F_{256}\), viewed for the moment simply as an
eight-dimensional \(\F\)-space. Put
\begin{equation}\label{eq:exterior-model}
 \mathcal M=\Lambda^2E^*\oplus\Lambda^2E,\qquad
 Q_8(X,\,Y)=\pair{X}{Y}.
\end{equation}
The pairing in \eqref{eq:exterior-model} is the natural perfect
pairing between the two exterior powers.
In a basis, \(X\) and \(Y\) are represented by alternating
\(8\times8\) matrices, and
\[
 Q_8(X,\,Y)=\sum_{0\le i<j\le7}X_{ij}Y_{ij}.
\]
In particular, this quadratic form is not \(\tr(XY)\), which
vanishes identically in characteristic two.

The standard subgroup of type \(A_7\) in the split group of type
\(E_7\) gives its minuscule representation in the form
\eqref{eq:exterior-model}, with the natural \(\operatorname{SL}(E)\)-action
on \(\Lambda^2E\) and its dual on \(\Lambda^2E^*\).
In the usual Euclidean realization of the weight lattice, the vectors
\(e_i\wedge e_j\) and \(e^i\wedge e^j\) have weights
\(\lambda_{ij}=\varepsilon_i+\varepsilon_j-\tfrac14\sum_k\varepsilon_k\)
and \(-\lambda_{ij}\), respectively.
Let \(\Omega_8\) be the closed \(E_7\)-orbit through
\([0,\,e_0\wedge e_1]\), its highest-weight variety.
We use the unique nonzero volume form over \(\F\).

\begin{lemma}\label{lem:e7-models}
There is an \(\F\)-linear isomorphism
\[
 \Psi:\mathcal E\longrightarrow\mathcal M
\]
of the two split minuscule \(E_7\)-models which carries
\(\Omega\) to \(\Omega_8\). Every such isomorphism is an
isometry from \(Q\) to \(Q_8\).
\end{lemma}
\begin{proof}
The cubic and weight-coordinate constructions cited above are
models over \(\F\) of the same split minuscule representation.
Thus an equivariant isomorphism can be chosen over \(\F\);
it carries the highest-weight variety to the highest-weight
variety.

We check the quadratic normalization after extending scalars
to \(k\). The minuscule \(E_7\)-module in characteristic two has
a nonzero invariant quadratic form, unique up to a scalar;
see \cite{GG}, Remark~5.5.
In the cubic model, the algebraic \(E_6\)-Levi and its central
torus force such a form to be
\[
 c_1\alpha\beta+c_2\pair{B}{a}.
\]
Indeed, the torus weights on the four coordinates
\((\alpha,\,a;\,\beta,\,B)\) can be taken to be
\((-3,\,-1,\,3,\,1)\), and the \(27\)-dimensional modules are
irreducible duals. The invariant form vanishes on the
highest-weight line by torus invariance, and hence on \(\Omega\).
Evaluating it
on \(f_a\) gives
\[
 (c_1+c_2)N(a)=0.
\]
Thus \(c_1=c_2\ne0\), and this form is a scalar multiple of \(Q\).

In the exterior-power model, invariance under the algebraic
\(\operatorname{SL}_8\)-subgroup similarly leaves only a scalar
multiple of the natural pairing \(Q_8\).
Consequently \(\Psi\) preserves the two forms up to a nonzero
scalar. Since \(\Psi\), \(Q\), \(Q_8\) are defined over \(\F\), that scalar
belongs to \(\F^\times=\{1\}\).
\end{proof}

We need only two consequences of the quadratic equations of
\(\Omega_8\).

\begin{lemma}\label{lem:root-quadrics}
Over any extension field \(K/\F\), every representative
\((X,\,Y)\) of a point of \(\Omega_8(K)\) satisfies
\begin{equation}\label{eq:rank-one-conditions}
 XY=\lambda I_8\quad\text{for some }\lambda\in K,
 \qquad
 \rank X\le2\ \Longleftrightarrow\ \rank Y\le2.
\end{equation}
\end{lemma}
\begin{proof}
In a volume-one basis, the root-square equations are
\[
 (XY)_{ij}=0\quad(i\ne j),\qquad
 \operatorname{Pf}(X_I)=\operatorname{Pf}(Y_{I^c})
       \quad(|I|=4).
\]
Here \(I\) ranges over four-subsets of the eight basis indices,
and \(X_I\) denotes the corresponding principal submatrix.
These are the \(56+70=126\) integral root quadrics of
\cite{LV}, Section~4, reduced modulo two; see also
\cite{DSSV}, Sections~10.2.1--10.2.2 and Theorem~10.6.
For the root \(\varepsilon_i-\varepsilon_j\), the six weight pairs
give \(\sum_{k\ne i,j}Y_{ik}X_{jk}=(XY)_{ji}\).
For \(\alpha_I=\sum_{i\in I}\varepsilon_i-\tfrac12\sum_k\varepsilon_k\),
\(|I|=4\), they give the three terms of \(\operatorname{Pf}(Y_I)\)
and the three terms of \(\operatorname{Pf}(X_{I^c})\).
All integral signs become plus signs modulo two, yielding the
displayed equations after reindexing.

The \(\operatorname{SL}(E)\)-invariance of \(\Omega_8\) shows
that \(XY\) is diagonal after every elementary change of basis.
Under such a change, \(XY\) is conjugated. A diagonal matrix
whose conjugates by all elementary transvections are diagonal
has equal diagonal entries. Hence \(XY\) is scalar.
Finally, an alternating matrix has rank at most two exactly
when all its principal \(4\times4\) Pfaffians vanish. The
complementary-Pfaffian equations give the rank equivalence.
\end{proof}

\subsection{The finite-field construction}

Using multiplication in \(E\), define the \(\F\)-linear map
\begin{equation}\label{eq:mu-map}
 \mu:\Lambda^2E\longrightarrow E,\qquad
 \mu(u\wedge v)=uv(u+v).
\end{equation}
It is well defined because \(uv(u+v)=u^2v+uv^2\) is
alternating and \(\F\)-bilinear.
Use the field-trace pairing to identify \(E^*\) with \(E\).
The transpose of \(\mu\) is then
\begin{equation}\label{eq:trace-form}
 \mu^*(a)=b_a,\qquad
 b_a(u,\,v)=\operatorname{Tr}_{E/\F}\bigl(a\,uv(u+v)\bigr).
\end{equation}

\begin{theorem}\label{thm:trace-avoidance}
The subspace
\begin{equation}\label{eq:trace-H}
 \mathcal H=\im\mu^*\oplus\ker\mu
       \subset\Lambda^2E^*\oplus\Lambda^2E
\end{equation}
is maximal totally singular for \(Q_8\), and
\[
 \mathbb P(\mathcal H)(\F)\cap\Omega_8(\F)=\varnothing.
\]
\end{theorem}
\begin{proof}
For \(a\ne0\), trace invariance gives
\[
 b_a(u,\,v)=\operatorname{Tr}_{E/\F}
       \bigl((au^2+a^{128}u^{128})v\bigr).
\]
Nondegeneracy of the trace pairing implies that every radical
vector \(u\) satisfies
\[
 0=(au^2+a^{128}u^{128})^2=a^2u^4+au.
\]
This nonzero polynomial has degree four, so the radical has
at most four elements and \(\rank b_a\ge6\).
In particular \(\mu^*\) is injective. Thus
\(\dim\im\mu^*=8\) and \(\dim\ker\mu=20\).
Since \(\ker\mu\) annihilates \(\im\mu^*\), the
\(28\)-dimensional space \(\mathcal H\) is totally singular,
and hence maximal.

Suppose that a nonzero rational vector \((X,\,Y)\in\mathcal H\)
represents a point of \(\Omega_8\). Write \(X=b_a\).
By Lemma~\ref{lem:root-quadrics}, \(XY=\lambda I_8\).
We show that \(\lambda=0\).
After extending scalars to \(E\), use the coordinates
\(x_i(u)=u^{2^i}\), with \(i\in\mathbb Z/8\).
They form a basis of \((E\otimes_{\F}E)^*\) by separability.
Expanding the trace gives
\begin{equation}\label{eq:cycle-form}
 X=\sum_{i\in\mathbb Z/8}a^{2^i}\,x_i\wedge x_{i+1}.
\end{equation}
For the rational bivector \(Y=\sum_r u_r\wedge v_r\), its
coefficients in the dual basis satisfy
\[
 \begin{aligned}
 Y_{i,i+1}
 &=\sum_r\bigl(u_r^{2^i}v_r^{2^{i+1}}
              +v_r^{2^i}u_r^{2^{i+1}}\bigr)\\
 &=\mu(Y)^{2^i}=0.
 \end{aligned}
\]
Here the indices are taken modulo eight, using \(u^{256}=u\)
for \(u\in E\).
Thus \(X\) is supported on the edges of an eight-cycle and
\(Y\) vanishes on those edges. Every diagonal entry of \(XY\)
is zero, so \(\lambda=0\).

If \(X\ne0\), the rank bound and \(XY=0\) give
\(\rank Y\le2\). Lemma~\ref{lem:root-quadrics} then gives
\(\rank X\le2\), a contradiction.
If \(X=0\), the same lemma gives \(\rank Y\le2\).
Since \(Y\ne0\) is rational, it has the form
\(u\wedge v\) for \(\F\)-linearly independent \(u\) and \(v\) in \(E\).
But \(Y\in\ker\mu\) gives \(uv(u+v)=0\), impossible in a field.
\end{proof}

Choose an isomorphism \(\Psi\) of the two split \(E_7\)-models
as in Lemma~\ref{lem:e7-models}, and set
\begin{equation}\label{eq:theoretical-H}
 H=(\Psi\circ\Phi)^{-1}(\mathcal H)\subset D.
\end{equation}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Lemma~\ref{lem:e7-models},
Proposition~\ref{prop:bad-in-freudenthal}, and
Theorem~\ref{thm:trace-avoidance} show that \(H\) is maximal
totally singular and avoids \(\mathcal B\).
The extremality criterion, Corollary~\ref{cor:extremality},
therefore gives the strongly rational self-dual extremal
extension \(V_H=\bigoplus_{d\in H}U_d\).
\end{proof}

\section{The automorphism group}
\label{sec:aut-U}

\begin{lemma}\label{lem:freudenthal-stabilizer}
The setwise stabilizer of \(\mathcal B\) in
\(\operatorname{GL}_{\F}(\mathcal E)\) is \(E_7(2)\) in its
\(56\)-dimensional minuscule representation.
\end{lemma}
\begin{proof}
By Proposition~\ref{prop:bad-in-freudenthal},
\(\mathcal B=\Omega(\F)\). Let \(I_2(\mathcal B)\) be the
space of homogeneous quadratic forms vanishing on \(\mathcal B\),
and put \(k=\overline{\F}\). We first show that
\(I_2(\mathcal B)\otimes_{\F} k=I_2(\Omega)\).
In the minuscule representation every root subgroup has the form
\(x_\alpha(t)=1+tN_\alpha\), with \(N_\alpha\) defined over \(\F\)
(\cite{LV}, Lemma~2).
For \(v\in\mathcal B\), the vector \(N_\alpha v\) is zero or
represents the point at infinity of the root-group line
\([v+tN_\alpha v]\subset\Omega\); hence
\(N_\alpha v\in\mathcal B\cup\{0\}\).
Also \(v+N_\alpha v=x_\alpha(1)v\in\mathcal B\).
A quadratic form vanishing at \(v\), \(N_\alpha v\), \(v+N_\alpha v\)
vanishes at \(v+tN_\alpha v\) for every \(t\in k\).
Thus \(I_2(\mathcal B)\otimes k\) is stable under all root subgroups
of \(E_7(k)\). Since it vanishes at a rational highest-weight
vector, it vanishes on its full projective orbit \(\Omega\), proving the equality.

Restriction of quadrics to \(\Omega\) surjects onto
\(H^0(\Omega,\,\mathcal O_\Omega(2))\)
(\cite{BL}, Corollary~4(1)); the Weyl dimension formula for
\(2\lambda_7\) gives dimension \(1463\) for this space.
Consequently
\[
 \dim I_2(\mathcal B)=\binom{57}{2}-1463=133.
\]
The \(133\) quadratic equations in \cite{LV}, Section~4,
vanish on \(\Omega\) and remain linearly independent in
characteristic two (\cite{LV}, Lemma~4). They therefore span
\(I_2(\mathcal B)\). Every linear transformation preserving \(\mathcal B\)
preserves the ideal they generate, whose stabilizer is the extended
Chevalley group by \cite{LV}, Theorem~1. Over \(\F\) this is
\(E_7(2)\), since the additional torus has trivial rational points
(\cite{LV}, Section~2). The reverse inclusion follows from the
minuscule action on \(\Omega(\F)\).
\end{proof}

\begin{theorem}\label{thm:aut-U}
The natural action of \(\Aut(U)\) on its fusion group is faithful.
Under the isometry \(\Phi\) of Proposition~\ref{prop:coordinates},
its image is the split group \(E_7(2)\) in its
\(56\)-dimensional minuscule representation. In particular,
\[
 \Aut(U)\cong E_7(2).
\]
\end{theorem}
\begin{proof}
\emph{Faithfulness and the upper bound.}
Put \(V=W\otimes W\) and \(\Gamma=\Aut(W)\).
By Section~\ref{sec:cohomology}, \(V\) is a simple-current
extension of \(U\) with support \(\ker\nu=G^*\subset D\);
the dual grading group is the original group \(G\).
The centralizer exact sequence for simple-current extensions
(\cite{ShLifts}, Corollary~2.2 and (2.2)) therefore applies.

Write
\[
 \zeta_1=\omega_W\otimes\one,\qquad
 \zeta_2=\one\otimes\omega_W,\qquad
 v=\zeta_1-\zeta_2.
\]
Since \(W_1=0\) and \(W_2^A=\C\omega_W\), the
\(\Delta A\)-fixed subspace of \(V_2\) is
\(\C\zeta_1\oplus\C\zeta_2\), and its
\((-1)\)-eigenspace under \(\sigma\) is \(\C v\).
For \(g\in C_{\Aut(V)}(G)\), we thus have \(g(v)=\lambda v\).
The identity \(v_1v=2(\zeta_1+\zeta_2)\) gives
\(\lambda^2=1\). Hence \(g\) fixes or interchanges
\(\zeta_1\) and \(\zeta_2\). The identities
\[
 W\otimes\one=\ker(\zeta_2)_1,\qquad
 \one\otimes W=\ker(\zeta_1)_1
\]
show that \(g\) fixes or interchanges the tensor factors.
Thus \(g=(b_1,\,b_2)\sigma^\epsilon\) for
\(b_1\) and \(b_2\) in \(\Gamma\). Commutation with \(\sigma\) gives
\(b_1=b_2=b\), and commutation with \(\Delta A\) gives
\(b\in C_\Gamma(A)=A\)
(\cite{Sh}, Proposition~2.18). Therefore
\begin{equation}\label{eq:centralizer-G}
 C_{\Aut(V)}(G)=G.
\end{equation}
An automorphism of \(U\) acting trivially on \(D\) fixes
the isomorphism class of every \(G\)-eigenspace in \(V\).
The centralizer exact sequence lifts it to
\(C_{\Aut(V)}(G)=G\), whose restriction to \(U\) is trivial.
This proves faithfulness. Every automorphism of \(U\)
preserves fusion and conformal weights, and hence \(q\)
and \(\mathcal B\). Lemma~\ref{lem:freudenthal-stabilizer}
now gives \(\Aut(U)\le E_7(2)\).

\emph{A maximal parabolic subgroup.}
The subgroup
\[
 N_0=(A\times1)\Delta\Gamma\le\Aut(V)
\]
normalizes \(G\). Indeed, diagonal automorphisms normalize
\(\Delta A\) and commute with \(\sigma\), while
\((a,\,1)\sigma(a,\,1)^{-1}=d_a\sigma\) for \(a\in A\).
By the normalizer exact sequence
(\cite{ShLifts}, Corollary~2.2 and (2.1)), the kernel of
restriction \(N_0\to\Aut(U)\) is
\(N_0\cap G=\Delta A\). Its image \(P\) is therefore
\[
 P\cong N_0/\Delta A
   \cong A\rtimes(\Gamma/A)
   \cong2^{27}{:}E_6(2).
\]
The images of \(A\times1\) and \(\Delta\Gamma\) have
trivial intersection, and the second image is
\(\Gamma/A\).
The class \(E_{1,0}\) in \eqref{eq:character-module},
which contains \(v\), is invariant under \(P\).
Thus \(P\) fixes
\(f_\infty=(0,\,0;\,1,\,0)\in\mathcal B\).
The point stabilizer in \(E_7(2)\) has order
\(2^{27}|E_6(2)|\), so \(P=P_7(2)\).
In the standard \(BN\)-pair, every subgroup containing a Borel
subgroup is parabolic. Since \(P_7(2)\) corresponds to omitting
one simple root, \(P\) is maximal in \(E_7(2)\).

\emph{A four-factor permutation.}
Return to \(R=V_{\BW_{16}}^+\) and the diagonal
decomposition \eqref{eq:diagonal-W}. Put
\(\mathcal T=S_{10}^*\le A\), the group acting by characters on
that decomposition, and let
\[
 \rho:N_\Gamma(\mathcal T)\longrightarrow\Aut(R^{\otimes2})
\]
be restriction. Define
\[
 C_R=\ker\bigl(\Aut(R)\longrightarrow\Aut(S_{10})\bigr),
 \qquad A_0=\rho^{-1}(\Delta C_R).
\]
Shimakura's descriptions give
\[
 C_R\cong2^{16},\qquad \ker\rho=\mathcal T,\qquad
 A=\langle A_0,\,\iota\rangle
\]
(\cite{Sh}, Proposition~1.8(4)--(5), (2.2) and (2.4)),
where \(\iota\) is the literal flip already used in
Section~\ref{sec:weights}.

Use the same representative \(R_s\) in every tensor position.
The tensor-product theorem for intertwining operators
(\cite{ADL}, Theorem~2.10) and fusion multiplicity one
give each component of the vertex operator of \(W\)
in the form \(c_{s,t}I_{s,t}^{\otimes2}\), where
\(I_{s,t}\) is an intertwining operator from
\(R_s\), \(R_t\) to \(R_{s+t}\).
It follows that
\[
 Z:=V^{\Delta \mathcal T}=\bigoplus_{s\in S_{10}}R_s^{\otimes4}
\]
has corresponding components
\(c_{s,t}^2I_{s,t}^{\otimes4}\).
Literal permutations of the four positions preserve these
operators, the vacuum and the conformal vector. They
therefore act on \(Z\) by VOA automorphisms.

For \(a\in A_0\) with \(\rho(a)=(c,\,c)\), choose an
implementing \(c\)-intertwiner \(\phi_{c,s}\) on \(R_s\).
It exists because \(C_R\) fixes each module class.
Schur's lemma gives
\[
 a|_{R_s^{\otimes2}}=\lambda_{a,s}\phi_{c,s}^{\otimes2},
 \qquad
 \Delta a|_{R_s^{\otimes4}}
       =\lambda_{a,s}^{\,2}\phi_{c,s}^{\otimes4}.
\]
Thus the displayed action of \(\Delta A_0\) on \(Z\), including
its scalar factors, commutes with all four-factor permutations.
The image \(\overline G\) of \(G\) on \(Z\) is generated
by this subgroup and
\[
 \delta=\Delta\iota=(12)(34),\qquad
 \sigma=(13)(24).
\]
The permutation \(\pi=(23)\) centralizes the image of \(\Delta A_0\)
and interchanges \(\delta\) and \(\sigma\). It therefore induces an
automorphism \(t\) of \(Z^{\overline G}=U\).

Every element of \(P\) fixes
\(w=\omega_W\otimes\omega_W\in U_4\).
Let \(\eta_i\) be the conformal vector in the \(i\)-th
copy of \(R\), whose conformal vector is \(\omega_R\). Then
\[
 \begin{aligned}
 w&=(\eta_1+\eta_2)_{-1}(\eta_3+\eta_4),\\
 t(w)&=(\eta_1+\eta_3)_{-1}(\eta_2+\eta_4).
 \end{aligned}
\]
Their components of fourfold weight \((2,\,2,\,0,\,0)\)
are respectively zero and
\(\omega_R\otimes\omega_R\otimes\one\otimes\one\ne0\).
Hence \(t\notin P\). Maximality of \(P\) now gives
\[
 E_7(2)=\langle P,\,t\rangle\le\Aut(U)\le E_7(2),
\]
as required.
\end{proof}

Changing \(\Psi\) in \eqref{eq:theoretical-H} conjugates \(H\)
under \(\Aut(U)\), by Lemma~\ref{lem:freudenthal-stabilizer}
and Theorem~\ref{thm:aut-U}. Hence the isomorphism class of
\(V_H\) is independent of this choice
(\cite{ShLifts}, Theorem~2.1).

The identities
\(\mu(cu\wedge cv)=c^3\mu(u\wedge v)\) and
\(\mu(u^2\wedge v^2)=\mu(u\wedge v)^2\)
show that \(\Gamma L_1(E)\cong255{:}8\le\operatorname{SL}(E)\)
preserves \(\mathcal H\).
Its inverse image under the normalizer restriction map has
kernel \(H^*\cong2^{28}\), so \(\Aut(V_H)\) contains a subgroup
of shape \(2^{28}.(255{:}8)\)
(\cite{ShLifts}, Corollary~2.2 and (2.1)).

\section{Characters}
\label{sec:characters}

Identify the fusion space with \((\mathcal E,\,Q)\) by
Proposition~\ref{prop:coordinates}, and write \(b\) for its polar
form. In this section \(q=e^{2\pi i\tau}\) is the character variable.
For \(d\in D\), put
\[
 \chi_d(\tau)=\tr_{U_d}q^{L_0-8/3},\qquad
 C_d(q)=q^{8/3}\chi_d(\tau).
\]
Thus the exponents of \(C_d\) are absolute conformal weights.
We determine these functions from the Barnes--Wall trace functions.

Let \(r_0\), \(r_{\mathrm s}\), \(r_{\mathrm n}\) be the graded dimensions
\(\tr q^{L_0}\) of the vacuum, a nonzero singular, and a
nonsingular \(R=V_{\BW_{16}}^+\)-module, respectively.
They are independent of the chosen label of each type by
\cite{Sh}, Proposition~1.8. For the two nonvacuum types, the
twisted Fock-space character gives
\begin{equation}\label{eq:R-products}
 \begin{aligned}
 p(t)&=\prod_{m\ge1}(1-t^{2m-1})^{-16},\\
 r_{\mathrm s}(q)&=8\,q\bigl(p(\sqrt q)+p(-\sqrt q)\bigr),\qquad
 r_{\mathrm n}(q)=8\,q\bigl(p(\sqrt q)-p(-\sqrt q)\bigr).
 \end{aligned}
\end{equation}
Indeed, the twisted lattice module is \(M(1)(\theta)\otimes T\),
where \(M(1)(\theta)\) is the symmetric algebra on the
half-integer Heisenberg modes; its involution is oscillator parity
(\cite{ADL}, Section~3.1, (3.7) and Proposition~3.2).
Its lowest-weight multiplicity is \(\dim T=16\), by the singular
lowest-weight dimension recorded after \eqref{eq:R-weights}.
Thus its graded dimension is \(16\,q\,p(\sqrt q)\), and its
integral and nonintegral parts give the two displayed characters.

Choose \(a_j\in A\) of Albert rank \(j\), where \(a_0=0\), and set
\(w_j(q)=\tr_W(a_jq^{L_0})\), interpreting \(a_0\) as the identity
automorphism. With \(x=j(\tau)^{1/3}=E_4/\eta^8\), the character formula
(\cite{Hoehn95}, Satz~2.1.2) gives
\begin{equation}\label{eq:W-trace-inputs}
 \begin{aligned}
 w_0(q)&=q^{4/3}(x^4-992x),\\
 w_1(q)&=r_0(q^2)+527r_{\mathrm s}(q^2)+496r_{\mathrm n}(q^2),\\
 w_2(q)&=r_0(q^2)+15r_{\mathrm s}(q^2)-16r_{\mathrm n}(q^2),\\
 w_3(q)&=r_0(q^2)-17r_{\mathrm s}(q^2)+16r_{\mathrm n}(q^2).
 \end{aligned}
\end{equation}
The last three identities are \eqref{eq:flip-trace}, with the
rank assignment of Proposition~\ref{prop:rho}.
Equation~\eqref{eq:diagonal-W} determines the remaining
series uniquely by
\begin{equation}\label{eq:R-vacuum-series}
 r_0(q)^2=w_0(q)-527r_{\mathrm s}(q)^2-496r_{\mathrm n}(q)^2,
 \qquad r_0(0)=1.
\end{equation}
Hence these formulas specify all four trace functions to every order.

\begin{lemma}\label{lem:Albert-Fourier}
For \(B\in J^*\) of rank \(i\), including rank zero, put
\[
 P_{ij}=\sum_{\substack{a\in J\\\rank(a)=j}}(-1)^{\pair{B}{a}}.
\]
Then
\begin{equation}\label{eq:Albert-Fourier}
 P=\begin{pmatrix*}[r]
 1&139503&69193488&64884736\\
 1&8431&118544&-126976\\
 1&239&-4336&4096\\
 1&-273&4368&-4096
 \end{pmatrix*}.
\end{equation}
\end{lemma}
\begin{proof}
The character of the dual rank-one orbit
is \(\tr_{W_2}(a)-1\), so its values on the four primal orbits are
\((139503,\,8431,\,239,\,-273)\). From \eqref{eq:W-trace-inputs}, the
corresponding traces on \(W_3\) are
\[
 (69332992,\,126976,\,-4096,\,4096).
\]
Averaging this character and taking its inner product with the
dual rank-one orbit character give multiplicity one on the
trivial label and on each rank-one label. The remaining dimension
is \(69193488\). The two remaining dual orbit sizes are
\(69193488\) and \(64884736\), so nonnegative integral
multiplicities force multiplicity one on rank two and zero on
rank three. Subtracting the trivial and rank-one characters gives
the dual rank-two orbit character; Fourier orthogonality gives
the last orbit character. Finally, double counting
\(\sum_{\rank(a)=j,\,\rank(B)=i}(-1)^{\pair{B}{a}}\)
gives \eqref{eq:Albert-Fourier}. This calculation uses only the
natural duality \(J^*\times J\).
\end{proof}

For a dual rank-\(i\) label, the graded dimension of its
\(A\)-isotypic subspace in \(W\) is therefore
\begin{equation}\label{eq:W-isotypic-series}
 X_i(q)=2^{-27}\sum_{j=0}^3P_{ij}w_j(q).
\end{equation}
For an integer-power series \(F(t)\), write
\(F^{\mathrm{ev}}(t)=(F(t)+F(-t))/2\) and
\(F^{\mathrm{odd}}(t)=(F(t)-F(-t))/2\).

\begin{theorem}\label{thm:six-characters}
The action of \(\Aut(U)=E_7(2)\) on \(D\) has six orbits.
The orbit \(\mathcal O_1=\mathcal B\) consists of the
Freudenthal rank-one vectors; \(\mathcal O_2\) and \(\mathcal O_3\) are
the other two nonzero singular orbits. The labels \(+\), \(-\)
distinguish the two nonsingular orbits and are not signs of \(Q\).
Their sizes, absolute lowest weights, and lowest-weight
multiplicities are as follows.
\begin{center}
\normalfont
\begin{tabular}{crcr}
\toprule
Orbit & Size & \(h(U_d)\) & \(\dim(U_d)_{h(U_d)}\)\\
\midrule
\(\mathcal O_0=\{0\}\)&1&0&1\\
\(\mathcal O_1\)&277347807&2&1\\
\(\mathcal O_2\)&37518401085984&3&1\\
\(\mathcal O_3\)&35991278474747904&4&52\\
\(\mathcal O_+\)&18612496260661248&\(7/2\)&1\\
\(\mathcal O_-\)&17416300624084992&\(9/2\)&2432\\
\bottomrule
\end{tabular}
\end{center}

Write \(C_i\) for the normalized character of one module
with label in \(\mathcal O_i\), and put
\(\chi_i(\tau)=q^{-8/3}C_i(q)\). Then
\begin{equation}\label{eq:six-character-formulas}
 \begin{aligned}
 C_1(q)&=q^2X_0^{\mathrm{ev}}(\sqrt q),&
 C_+(q)&=q^2X_0^{\mathrm{odd}}(\sqrt q),\\
 C_2(q)&=q^2X_1^{\mathrm{ev}}(\sqrt q),&
 C_-(q)&=q^2X_3^{\mathrm{odd}}(\sqrt q),\\
 C_3(q)&=q^2X_3^{\mathrm{ev}}(\sqrt q),&
 C_0(q)&=C_1(q)+w_0(q^2).
 \end{aligned}
\end{equation}
Their expansions, after factoring out the leading power of \(q\), are
\begin{equation}\label{eq:six-character-expansions}
 \begin{aligned}
 \chi_0(\tau)
  &=q^{-8/3}\bigl(1+q^2+q^3+141988\,q^4+O(q^5)\bigr),\\
 \chi_1(\tau)
  &=q^{-8/3+2}\bigl(1+q+2484\,q^2+141988\,q^3+26371036\,q^4+O(q^5)\bigr),\\
 \chi_2(\tau)
  &=q^{-8/3+3}\bigl(1+188\,q+76452\,q^2+25285568\,q^3+3960027018\,q^4+O(q^5)\bigr),\\
 \chi_3(\tau)
  &=q^{-8/3+4}\bigl(52+72320\,q+25217856\,q^2\\
  &\hspace{25mm}{}+3959256576\,q^3+363041741728\,q^4+O(q^5)\bigr),\\
 \chi_+(\tau)
  &=q^{-8/3+7/2}\bigl(1+2484\,q+1529426\,q^2\\
  &\hspace{25mm}{}+342144728\,q^3+40118653735\,q^4+O(q^5)\bigr),\\
 \chi_-(\tau)
  &=q^{-8/3+9/2}\bigl(2432+1528320\,q+342129920\,q^2\\
  &\hspace{25mm}{}+40118506496\,q^3+2979007126400\,q^4+O(q^5)\bigr).
 \end{aligned}
\end{equation}
The vector \(\boldsymbol\chi=(\chi_d)_{d\in D}\), where
\(\chi_d=q^{-8/3}C_d\), satisfies
\begin{equation}\label{eq:character-modular-law}
 \begin{aligned}
 \chi_d(-1/\tau)&=2^{-28}\sum_{e\in D}(-1)^{b(d,\,e)}\chi_e(\tau),\\
 \chi_d(\tau+1)&=e^{-2\pi i(8/3)}(-1)^{Q(d)}\chi_d(\tau).
 \end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
The five vector-stabilizer shapes occurring in the minimal module
are listed in \cite{BBR}, Proposition~2.2; their indices sum to
\(2^{56}-1\), so each gives one nonzero orbit. By
Theorem~\ref{thm:aut-U}, the character is constant on each orbit.

\emph{Character formulas.}
The grading and commuting lifts on \(V(\sigma)\) were determined
in Step~2 of the proof of Proposition~\ref{prop:fusion-weight}.
Their simultaneous eigenspaces are the irreducible
\(U\)-constituents, by \eqref{eq:actual-category}, and their
normalized characters are
\(q^2X_i^{\mathrm{ev}}(\sqrt q)\) and
\(q^2X_i^{\mathrm{odd}}(\sqrt q)\).
Their lowest weights, for \(i=0\), \(1\), \(2\), \(3\), are respectively
\[
 (2,\,3,\,4,\,4),\qquad(7/2,\,7/2,\,7/2,\,9/2),
\]
as follows by expanding \eqref{eq:R-products}--\eqref{eq:W-isotypic-series}.
Together with the vacuum these exhibit six different characters,
so they distinguish all six orbits. In the coordinates of
Proposition~\ref{prop:coordinates}, these constituents have labels
\((1,\,0;\,\beta,\,B)\), with \(\beta\) the parity and \(B\) of rank \(i\).
This proves the first five formulas in
\eqref{eq:six-character-formulas}.

The symmetric and antisymmetric parts of
\((W\otimes W)^{\Delta A}\) have characters whose difference is
\(w_0(q^2)\), by the tensor-flip trace formula. The symmetric
part is \(U\); the antisymmetric part is the module
\(E_{1,0}\), which belongs to \(\mathcal B=\mathcal O_1\).
This proves the last formula. The displayed character expansions
follow by coefficient extraction from these exact identities.

\emph{Orbit sizes.}
Put \(b_0=|\mathcal B|\), \(e=(0,\,0;\,1,\,0)\), and
\(v_{\beta,B}=(1,\,0;\,\beta,\,B)\). The decomposition in
Proposition~\ref{prop:bad-set} gives, when \(\rank(B)=i\),
\begin{equation}\label{eq:rank-one-Fourier}
 \sum_{x\in\mathcal B}(-1)^{b(v_{\beta,B},\,x)}
 =-1+32P_{i1}+(-1)^\beta\sum_{j=0}^3P_{ij}(-1)^{[j=3]}.
\end{equation}
The untwisted part contributes \(-1\). For each diagonal
rank-one label, \eqref{eq:beta-normal} is a hyperbolic quadratic
form of rank ten, whose Gauss sum on its nondegenerate quotient
is \(32\); this gives the middle term. The permutation part
gives the last term by \eqref{eq:f-vector}.
On the five nonzero orbits, in the order of the table, these
Fourier values are
\[
 \lambda_i=(8912351,\,523743,\,-545,\,15839,\,-16929).
\]
The slice \(b(e,\,d)=1\) consists of the irreducible constituents
of the \(2^{27}\) permutation-twisted modules.
Translations \(r_a\) identify their character distributions.
The intersections of this slice with the five orbits therefore
have sizes \(2^{27}k_i\), where
\[
 k_i=(1,\,139503,\,134078224,\,69332992,\,64884736).
\]
Count pairs \((x,\,d)\in\mathcal B\times\mathcal O_i\) with
\(b(x,\,d)=1\). Transitivity on \(\mathcal B\) gives
\[
 |\mathcal O_i|\,\frac{b_0-\lambda_i}{2}
       =b_0\,2^{27}k_i.
\]
This yields the stated orbit sizes.

\emph{Modular transformations.}
The ribbon equivalence \eqref{eq:actual-category}
identifies the categorical \(S\)-matrix with the Fourier matrix
of \((D,\,Q)\), with normalization \(|D|^{-1/2}=2^{-28}\).
The modular transformation theorem
(\cite{EMS}, Theorem~3.4) gives the first identity in
\eqref{eq:character-modular-law}; the second follows from
\(h(U_d)\equiv Q(d)/2\pmod\Z\) and \(c(U)=64\).
\end{proof}

The first nonvacuum Virasoro highest-weight vectors of \(U\)
occur in weight four and span a \(141986\)-dimensional space.
This space affords the smallest nontrivial irreducible complex
representation of \(E_7(2)\), whose degree is listed in
\cite{LuE7}.

The group of \(\F\)-linear permutations of \(D\) preserving
all the functions \(\chi_d\) is \(E_7(2)\).
Theorem~\ref{thm:aut-U} gives one inclusion.
Conversely, preservation of the characters preserves the
weight-two locus \(\mathcal O_1=\mathcal B\), whose linear
stabilizer is \(E_7(2)\) by Lemma~\ref{lem:freudenthal-stabilizer}.

\begin{proof}[Proof of Theorem~\ref{thm:U-structure}]
Combine \eqref{eq:U-low}, Proposition~\ref{prop:associator-zero},
Proposition~\ref{prop:bad-in-freudenthal}, and
Theorems~\ref{thm:aut-U} and~\ref{thm:six-characters}.
\end{proof}

\paragraph{The extremal extension.}
By my thesis (\cite{Hoehn95}, Satz~2.1.2 and~(5.2)), the character
of any extremal self-dual VOA of central charge \(64\) is a
polynomial in
\(x=j(\tau)^{1/3}=E_4/\eta^8=q^{-1/3}(1+248\,q+4124\,q^2+\cdots)\).
The extremal initial coefficients give
\begin{equation}\label{eq:character}
\begin{aligned}
 Z_{V_H}(\tau)
 &=\tr_{V_H}q^{L_0-8/3}
   =x^8-1984x^5+705057x^2\\
 &=q^{-8/3}\bigl(1+q^2+278512\,q^3+13996663144\,q^4+O(q^5)\bigr).
\end{aligned}
\end{equation}
In particular, the weight-three Virasoro highest-weight space
has dimension \(278511\).

For any maximal totally singular \(H\) avoiding \(\mathcal O_1\),
the only nonzero orbits meeting \(H\) are
\(\mathcal O_2\) and \(\mathcal O_3\).
The weight-three coefficient and \(|H|=2^{28}\) therefore give
\[
 |H\cap\mathcal O_2|=278511,\qquad
 |H\cap\mathcal O_3|=268156944,
\]
and hence
\[
 Z_{V_H}=\chi_0+278511\,\chi_2+268156944\,\chi_3.
\]
Here \(\chi_i=q^{-8/3}C_i\), with \(C_i\) as in
Theorem~\ref{thm:six-characters}.

\newcommand{\etalchar}[1]{$^{#1}$}


\begin{thebibliography}{DMNO13}

\bibitem[ABD04]{ABD}
Toshiyuki Abe, Geoffrey Buhl, and Chongying Dong.
\newblock Rationality, regularity, and {$C_2$}-cofiniteness.
\newblock {\em Transactions of the American Mathematical Society},
  356(8):3391--3402, 2004.
\newblock \href{https://arxiv.org/abs/math/0204021v1}{arXiv:math/0204021v1};
  \href{https://doi.org/10.1090/S0002-9947-03-03413-5}{doi:10.1090/S0002-9947-03-03413-5}.

\bibitem[ADL05]{ADL}
Toshiyuki Abe, Chongying Dong, and Hai-Sheng Li.
\newblock Fusion rules for the vertex operator algebras
  \(M(1)^+\) and \(V_L^+\).
\newblock {\em Communications in Mathematical Physics},
  253(1):171--219, 2005.
\newblock \href{https://arxiv.org/abs/math/0310425v1}{arXiv:math/0310425v1};
  \href{https://doi.org/10.1007/s00220-004-1132-5}{doi:10.1007/s00220-004-1132-5}.

\bibitem[AKM07]{AvramisEtAl2007}
Spyros~D. Avramis, Alex Kehagias, and Constantina Mattheopoulou.
\newblock Three-dimensional {AdS} gravity and extremal {CFTs} at {$c=8m$}.
\newblock {\em Journal of High Energy Physics}, 11:022, 2007.
\newblock \href{https://arxiv.org/abs/0708.3386}{arXiv:0708.3386}.

\bibitem[Ash20]{Ashrafi2020}
Maryam Ashrafi.
\newblock Three dimensional pure gravity and generalized {Hecke} operators.
\newblock {\em Journal of High Energy Physics}, 09:083, 2020.
\newblock \href{https://arxiv.org/abs/2004.04424}{arXiv:2004.04424}.

\bibitem[BBR15]{BBR}
John Ballantyne, Chris Bates, and Peter Rowley.
\newblock The maximal subgroups of \(E_7(2)\).
\newblock {\em LMS Journal of Computation and Mathematics},
  18(1):323--371, 2015.
\newblock \href{https://doi.org/10.1112/S1461157015000030}{doi:10.1112/S1461157015000030}.

\bibitem[BDFK15]{BenjaminEtAl2015}
Nathan Benjamin, Ethan Dyer, A.~Liam Fitzpatrick, and Shamit Kachru.
\newblock An extremal {$N=2$} superconformal field theory.
\newblock {\em Journal of Physics A: Mathematical and Theoretical},
  48(49):495401, 2015.
\newblock \href{https://arxiv.org/abs/1507.00004}{arXiv:1507.00004}.

\bibitem[BDM02]{BDM}
Katrina Barron, Chongying Dong, and Geoffrey Mason.
\newblock Twisted sectors for tensor product vertex operator algebras
  associated to permutation groups.
\newblock {\em Communications in Mathematical Physics}, 227:349--384, 2002.
\newblock \href{https://arxiv.org/abs/math/9803118v2}{arXiv:math/9803118v2};
  \href{https://doi.org/10.1007/s002200200633}{doi:10.1007/s002200200633}.

\bibitem[BL03]{BL}
Michel Brion and Venkatramani Lakshmibai.
\newblock A geometric approach to standard monomial theory.
\newblock {\em Representation Theory}, 7:651--680, 2003.
\newblock \href{https://arxiv.org/abs/math/0111054v1}{arXiv:math/0111054v1};
  \href{https://doi.org/10.1090/S1088-4165-03-00211-5}
  {doi:10.1090/S1088-4165-03-00211-5}.

\bibitem[BN98]{BachocNebe1998}
Christine Bachoc and Gabriele Nebe.
\newblock Extremal lattices of minimum \(8\) related to the
  {Mathieu} group \(M_{22}\).
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  494:155--171, 1998.
\newblock \href{https://doi.org/10.1515/crll.1998.004}
  {doi:10.1515/crll.1998.004}.

\bibitem[CC88]{CC}
Arjeh~M. Cohen and Bruce~N. Cooperstein.
\newblock The {$2$}-spaces of the standard {$E_6(q)$}-module.
\newblock {\em Geometriae Dedicata}, 25(1--3):467--480, 1988.
\newblock \href{https://ir.cwi.nl/pub/1733/1733D.pdf}{Author-institute PDF};
  \href{https://doi.org/10.1007/BF00191937}{doi:10.1007/BF00191937}.

\bibitem[CKM24]{CKM}
Thomas Creutzig, Shashank Kanade, and Robert McRae.
\newblock Tensor categories for vertex operator superalgebra extensions.
\newblock {\em Memoirs of the American Mathematical Society}, 295(1472), 2024.
\newblock \href{https://arxiv.org/abs/1705.05017v2}{arXiv:1705.05017v2};
  \href{https://doi.org/10.1090/memo/1472}{doi:10.1090/memo/1472}.

\bibitem[CM18]{CM}
Scott Carnahan and Masahiko Miyamoto.
\newblock Regularity of fixed-point vertex operator subalgebras.
\newblock \href{https://arxiv.org/abs/1603.05645v4}{arXiv:1603.05645v4}, 2018.
\bibitem[DMNO13]{DMNO}
Alexei Davydov, Michael M{\"u}ger, Dmitri Nikshych, and Victor Ostrik.
\newblock The {Witt} group of non-degenerate braided fusion categories.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  677:135--177, 2013.
\newblock \href{https://arxiv.org/abs/1009.2117v2}{arXiv:1009.2117v2};
  \href{https://doi.org/10.1515/crelle.2012.014}{doi:10.1515/crelle.2012.014}.

\bibitem[DNR25]{DNR}
Chongying Dong, Siu-Hung Ng, and Li~Ren.
\newblock Orbifolds and minimal modular extensions.
\newblock {\em Advances in Mathematics}, 462:110103, 2025.
\newblock \href{https://arxiv.org/abs/2108.05225v2}{arXiv:2108.05225v2};
  \href{https://doi.org/10.1016/j.aim.2025.110103}{doi:10.1016/j.aim.2025.110103}.

\bibitem[DSSV24]{DSSV}
Anneleen De~Schepper, Jeroen Schillewaert, Hendrik Van~Maldeghem,
  and Magali Victoor.
\newblock Construction and characterisation of the varieties of the
  third row of the {Freudenthal--Tits} magic square.
\newblock {\em Geometriae Dedicata}, 218(1):Paper No.~20, 57~pp., 2024.
\newblock Section and theorem numbers follow the
  \href{https://cage.ugent.be/~hvm/artikels/269.pdf}{68-page author preprint};
  \href{https://doi.org/10.1007/s10711-023-00864-1}
  {doi:10.1007/s10711-023-00864-1}.

\bibitem[DXY25]{DongXuYu2025}
Chongying Dong, Feng Xu, and Nina Yu.
\newblock Fusion products of twisted modules in permutation orbifolds: {II}.
\newblock {\em Communications in Mathematical Physics}, 406:224, 2025.
\newblock \href{https://arxiv.org/abs/2411.15751v1}{arXiv:2411.15751v1};
  \href{https://doi.org/10.1007/s00220-025-05404-4}{doi:10.1007/s00220-025-05404-4}.

\bibitem[Gab07]{Gaberdiel2007}
Matthias~R. Gaberdiel.
\newblock Constraints on extremal self-dual {CFTs}.
\newblock {\em Journal of High Energy Physics}, 11:087, 2007.
\newblock \href{https://arxiv.org/abs/0707.4073}{arXiv:0707.4073}.

\bibitem[Gai12]{Gaiotto2008}
Davide Gaiotto.
\newblock Monster symmetry and extremal {CFTs}.
\newblock {\em Journal of High Energy Physics}, 11:149, 2012.
\newblock \href{https://arxiv.org/abs/0801.0988}{arXiv:0801.0988};
  \href{https://doi.org/10.1007/JHEP11(2012)149}{doi:10.1007/JHEP11(2012)149}.

\bibitem[GG15]{GG}
Skip Garibaldi and Robert~M. Guralnick.
\newblock Simple groups stabilizing polynomials.
\newblock {\em Forum of Mathematics, Pi}, 3:e3, 41~pp., 2015.
\newblock \href{https://www.garibaldibros.com/linked-files/2015-GG.pdf}
  {Author PDF};
  \href{https://doi.org/10.1017/fmp.2015.3}{doi:10.1017/fmp.2015.3}.

\bibitem[GGK{\etalchar{+}}08]{GaberdielEtAl2008}
Matthias~R. Gaberdiel, Sergei Gukov, Christoph~A. Keller, Gregory~W. Moore, and
  Hirosi Ooguri.
\newblock Extremal {$N=(2,2)$} {2D} conformal field theories and constraints of
  modularity.
\newblock {\em Communications in Number Theory and Physics}, 2(4):743--801,
  2008.
\newblock \href{https://arxiv.org/abs/0805.4216}{arXiv:0805.4216}.

\bibitem[GK08]{GaberdielKeller2008}
Matthias~R. Gaberdiel and Christoph~A. Keller.
\newblock Modular differential equations and null vectors.
\newblock {\em Journal of High Energy Physics}, 09:079, 2008.
\newblock \href{https://arxiv.org/abs/0804.0489v3}{arXiv:0804.0489v3}.

\bibitem[GK19]{GemuendenKeller2019}
Thomas Gem{\"u}nden and Christoph~A. Keller.
\newblock Orbifolds of lattice vertex operator algebras at {$d=48$} and
  {$d=72$}.
\newblock {\em Journal of Algebra}, 523:93--118, 2019.
\newblock \href{https://arxiv.org/abs/1802.10581}{arXiv:1802.10581}.

\bibitem[GK21]{GK}
Thomas Gem{\"u}nden and Christoph~A. Keller.
\newblock Non-abelian orbifolds of lattice vertex operator algebras.
\newblock {\em Journal of Algebra}, 585:656--696, 2021.
\newblock \href{https://arxiv.org/abs/1909.09626}{arXiv:1909.09626};
  \href{https://doi.org/10.1016/j.jalgebra.2021.06.023}{doi:10.1016/j.jalgebra.2021.06.023}.

\bibitem[GKV10]{GaberdielKellerVolpato2010}
Matthias~R. Gaberdiel, Christoph~A. Keller, and Roberto Volpato.
\newblock Genus two partition functions of chiral conformal field theories.
\newblock {\em Communications in Number Theory and Physics}, 4(2):295--363,
  2010.
\newblock \href{https://arxiv.org/abs/1002.3371v2}{arXiv:1002.3371v2}.

\bibitem[GPR23]{GPR}
Skip Garibaldi, Holger~P. Petersson, and Michel~L. Racine.
\newblock Albert algebras over \(\mathbb Z\) and other rings.
\newblock {\em Forum of Mathematics, Sigma}, 11:e18, 38~pp., 2023.
\newblock \href{https://arxiv.org/abs/2205.09896}{arXiv:2205.09896};
  \href{https://doi.org/10.1017/fms.2023.7}{doi:10.1017/fms.2023.7}.
\newblock Section and theorem numbers follow the published version.

\bibitem[Gui26]{Gui}
Bin Gui.
\newblock Genus-zero permutation-twisted conformal blocks for tensor product
  vertex operator algebras: the tensor-factorizable case.
\newblock {\em Communications in Contemporary Mathematics}, 28(2):2550034,
  2026.
\newblock \href{https://arxiv.org/abs/2111.04662v4}{arXiv:2111.04662v4} (16 March
  2025);
  \href{https://doi.org/10.1142/S0219199725500348}{doi:10.1142/S0219199725500348}.

\bibitem[GY07]{GaiottoYin2007}
Davide Gaiotto and Xi~Yin.
\newblock Genus two partition functions of extremal conformal field theories.
\newblock {\em Journal of High Energy Physics}, 08:029, 2007.
\newblock \href{https://arxiv.org/abs/0707.3437}{arXiv:0707.3437}.

\bibitem[Har16]{Harrison2016}
Sarah~M. Harrison.
\newblock Extremal chiral {$\mathcal N=4$} {SCFT} with {$c=24$}.
\newblock {\em Journal of High Energy Physics}, 11:006, 2016.
\newblock \href{https://arxiv.org/abs/1602.06930}{arXiv:1602.06930}.

\bibitem[H{\"o}h95]{Hoehn95}
Gerald H{\"o}hn.
\newblock {\em Selbstduale Vertexoperatorsuperalgebren und das Babymonster}.
\newblock PhD thesis, Rheinische Friedrich-Wilhelms-Universit{\"a}t Bonn, 1995.
\newblock Bonner Mathematische Schriften \textbf{286} (1996), 1--85;
  \href{https://arxiv.org/abs/0706.0236}{arXiv:0706.0236}.

\bibitem[H{\"o}h03]{HoehnGenera}
Gerald H{\"o}hn.
\newblock Genera of vertex operator algebras and three-dimensional
  topological quantum field theories.
\newblock In {\em Vertex operator algebras in mathematics and physics},
  volume~39 of {\em Fields Institute Communications}, pages 89--107.
  American Mathematical Society, 2003.
\newblock \href{https://arxiv.org/abs/math/0209333v2}{arXiv:math/0209333v2}.

\bibitem[H{\"o}h08a]{HoehnCD}
Gerald H{\"o}hn.
\newblock Conformal designs based on vertex operator algebras.
\newblock {\em Advances in Mathematics}, 217(5):2301--2335, 2008.
\newblock Preprint first posted 23 January 2007;
  \href{https://arxiv.org/abs/math/0701626}{arXiv:math/0701626};
  \href{https://doi.org/10.1016/j.aim.2007.11.003}{doi:10.1016/j.aim.2007.11.003}.

\bibitem[H{\"o}h08b]{Hoehn2008Large}
Gerald H{\"o}hn.
\newblock Self-dual vertex operator superalgebras of large minimal weight.
\newblock \href{https://arxiv.org/abs/0801.1822}{arXiv:0801.1822}, 2008.

\bibitem[Hua08]{Hua}
Yi-Zhi Huang.
\newblock Rigidity and modularity of vertex tensor categories.
\newblock {\em Communications in Contemporary Mathematics},
  10(Suppl.~1):871--911, 2008.
\newblock \href{https://arxiv.org/abs/math/0502533v2}{arXiv:math/0502533v2};
  \href{https://doi.org/10.1142/S0219199708003083}{doi:10.1142/S0219199708003083}.

\bibitem[JT26]{JiTian2026}
Ziming Ji and Jiahua Tian.
\newblock {CFTs} with large {Virasoro} primary gaps.
\newblock \href{https://arxiv.org/abs/2611.23231}{arXiv:2611.23231}, 2026.

\bibitem[KMZ18]{KellerMathysZadeh2018}
Christoph~A. Keller, Gr{\'e}goire Mathys, and Ida~G. Zadeh.
\newblock Bootstrapping chiral {CFTs} at genus two.
\newblock {\em Advances in Theoretical and Mathematical Physics},
  22(6):1447--1487, 2018.
\newblock \href{https://arxiv.org/abs/1705.05862}{arXiv:1705.05862}.

\bibitem[KRR26]{KellerRobertsRoberts2026}
Christoph~A. Keller, Ashley~Winter Roberts, and Jeremy Roberts.
\newblock {CFTs} with large gap from {Barnes--Wall} lattice orbifolds.
\newblock {\em Journal of High Energy Physics}, 04:009, 2026.
\newblock \href{https://arxiv.org/abs/2411.13646v2}{arXiv:2411.13646v2};
  \href{https://doi.org/10.1007/JHEP04(2026)009}{doi:10.1007/JHEP04(2026)009}.

\bibitem[LP23]{LinPei2023}
Ying-Hsuan Lin and Du~Pei.
\newblock Holomorphic {CFTs} and topological modular forms.
\newblock {\em Communications in Mathematical Physics}, 401(1):325--332, 2023.
\newblock \href{https://arxiv.org/abs/2112.10724}{arXiv:2112.10724}.

\bibitem[L{\"u}b01]{Lu}
Frank L{\"u}beck.
\newblock Small degree representations of finite {Chevalley} groups in defining
  characteristic.
\newblock {\em LMS Journal of Computation and Mathematics}, 4:135--169, 2001.
\newblock See Theorems 2.3 and 4.4 and Appendix A.51;
  \href{https://www.math.rwth-aachen.de/~Frank.Luebeck/chev/WMSmall/E6-50000.html}{author's
  $E_6$ dimension table}.

\bibitem[L{\"u}bE7]{LuE7}
Frank L{\"u}beck.
\newblock Conjugacy classes and character degrees of \(E_7(2)\).
\newblock Online data,
  \href{https://www.math.rwth-aachen.de/~Frank.Luebeck/chev/E72.html?LANG=en}
  {author's character-degree table}, accessed 20 November 2026.

\bibitem[LY26]{LamYu2026}
Ching~Hung Lam and Nina Yu.
\newblock Permutation orbifolds and simple current extensions.
\newblock \href{https://arxiv.org/abs/2606.16582v1}{arXiv:2606.16582v1}, 2026.

\bibitem[Man07]{Manschot2007}
Jan Manschot.
\newblock {$\mathrm{AdS}_3$} partition functions reconstructed.
\newblock {\em Journal of High Energy Physics}, 10:103, 2007.
\newblock \href{https://arxiv.org/abs/0707.1159}{arXiv:0707.1159}.

\bibitem[McR21]{McR}
Robert McRae.
\newblock Twisted modules and {$G$}-equivariantization in logarithmic conformal
  field theory.
\newblock {\em Communications in Mathematical Physics}, 383(3):1939--2019,
  2021.
\newblock \href{https://arxiv.org/abs/1910.13226v2}{arXiv:1910.13226v2};
  \href{https://doi.org/10.1007/s00220-020-03882-2}{doi:10.1007/s00220-020-03882-2}.

\bibitem[MM10]{ManschotMoore2010}
Jan Manschot and Gregory~W. Moore.
\newblock A modern fareytail.
\newblock {\em Communications in Number Theory and Physics}, 4(1):103--159,
  2010.
\newblock \href{https://arxiv.org/abs/0712.0573}{arXiv:0712.0573}.

\bibitem[MW10]{MaloneyWitten2010}
Alexander Maloney and Edward Witten.
\newblock Quantum gravity partition functions in three dimensions.
\newblock {\em Journal of High Energy Physics}, 02:029, 2010.
\newblock \href{https://arxiv.org/abs/0712.0155}{arXiv:0712.0155}.

\bibitem[Neb12]{Nebe2012}
Gabriele Nebe.
\newblock An even unimodular {$72$}-dimensional lattice of minimum {$8$}.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  673:237--247, 2012.
\newblock Preprint first posted August 2010;
  \href{https://arxiv.org/abs/1008.2862}{arXiv:1008.2862}.

\bibitem[Neb14]{Nebe2014}
Gabriele Nebe.
\newblock A fourth extremal even unimodular lattice of dimension {$48$}.
\newblock {\em Discrete Mathematics}, 331:133--136, 2014.
\newblock \href{https://arxiv.org/abs/1312.3780}{arXiv:1312.3780};
  \href{https://doi.org/10.1016/j.disc.2014.05.011}{doi:10.1016/j.disc.2014.05.011}.

\bibitem[Que84]{Quebbemann1984}
H.-G. Quebbemann.
\newblock A construction of integral lattices.
\newblock {\em Mathematika}, 31(1):137--140, 1984.
\newblock \href{https://doi.org/10.1112/S0025579300010731}
  {doi:10.1112/S0025579300010731}.

\bibitem[roi26]{Roiban2026}
roiban1344.
\newblock An extremal even unimodular lattice in dimension {$112$}.
\newblock Unpublished computational draft, 2026.
\newblock Version \texttt{v2026-11-02};
  \href{https://github.com/roiban1344/112-dimensional-extremal-even-unimodular-lattice}
  {manuscript, defining matrices, and verification code}.

\bibitem[Sak26]{Sakamoto2026}
Ryotaro Sakamoto.
\newblock Two extremal even unimodular lattices of rank {$88$}.
\newblock \href{https://arxiv.org/abs/2609.15633v2}{arXiv:2609.15633v2}, 2026.
\newblock Version 2, 27 September 2026.

\bibitem[Shi07]{ShLifts}
Hiroki Shimakura.
\newblock Lifts of automorphisms of vertex operator algebras
  in simple current extensions.
\newblock {\em Mathematische Zeitschrift}, 256:491--508, 2007.
\newblock \href{https://arxiv.org/abs/math/0610671v1}{arXiv:math/0610671v1}.

\bibitem[Shi14]{Sh}
Hiroki Shimakura.
\newblock The automorphism group of the {$\mathbb{Z}_2$}-orbifold of the
  {Barnes--Wall} lattice vertex operator algebra of central charge {$32$}.
\newblock {\em Mathematical Proceedings of the Cambridge Philosophical
  Society}, 156(2):343--361, 2014.
\newblock \href{https://arxiv.org/abs/1310.6832}{arXiv:1310.6832};
  \href{https://doi.org/10.1017/S0305004113000704}{doi:10.1017/S0305004113000704}.

\bibitem[Shi18]{Shimada2018}
Ichiro Shimada.
\newblock An even extremal lattice of rank {$64$}.
\newblock {\em Journal of Number Theory}, 185:1--15, 2018.
\newblock \href{https://arxiv.org/abs/1710.02629}{arXiv:1710.02629};
  \href{https://doi.org/10.1016/j.jnt.2017.10.028}{doi:10.1016/j.jnt.2017.10.028}.

\bibitem[Shi22]{Shimada2022}
Ichiro Shimada.
\newblock A note on {Quebbemann}'s extremal lattices of rank {$64$}.
\newblock {\em Journal de th{\'e}orie des nombres de Bordeaux}, 34(3):813--826,
  2022.
\newblock \href{https://arxiv.org/abs/2106.04828}{arXiv:2106.04828};
  \href{https://doi.org/10.5802/jtnb.1229}{doi:10.5802/jtnb.1229}.

\bibitem[vEMS20]{EMS}
Jethro van Ekeren, Sven M{\"o}ller, and Nils~R. Scheithauer.
\newblock Construction and classification of holomorphic vertex operator
  algebras.
\newblock {\em Journal f{\"u}r die reine und angewandte Mathematik},
  759:61--99, 2020.
\newblock \href{https://arxiv.org/abs/1507.08142v3}{arXiv:1507.08142v3};
  \href{https://doi.org/10.1515/crelle-2017-0046}{doi:10.1515/crelle-2017-0046}.

\bibitem[VL16]{LV}
Nikolai~A. Vavilov and Alexander~Yu. Luzgarev.
\newblock Normalizer of the {Chevalley} group of type \(E_7\).
\newblock {\em Algebra i Analiz}, 27(6):57--88, 2015;
  English translation in {\em St. Petersburg Mathematical Journal},
  27(6):899--921, 2016.
\newblock \href{https://arxiv.org/abs/1605.04433v1}{arXiv:1605.04433v1};
  \href{https://doi.org/10.1090/spmj/1426}{doi:10.1090/spmj/1426}.

\bibitem[Wit07]{Witten2007}
Edward Witten.
\newblock Three-dimensional gravity revisited.
\newblock \href{https://arxiv.org/abs/0706.3359}{arXiv:0706.3359}, 2007.

\bibitem[Yin08]{Yin2008}
Xi~Yin.
\newblock Partition functions of three-dimensional pure gravity.
\newblock {\em Communications in Number Theory and Physics}, 2(2):285--324,
  2008.
\newblock \href{https://arxiv.org/abs/0710.2129}{arXiv:0710.2129}.

\end{thebibliography}
\end{document}